\documentclass[11pt,reqno]{amsart}

\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,array,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{ink}{RGB}{24,65,99}
\definecolor{sea}{RGB}{14,104,92}

\ifdefined\newcounteralias
  \newcommand{\sharedtheorem}[2]{\newtheorem{#1}[theorem]{#2}}
\else
  \usepackage{aliascnt}
  \newcommand{\sharedtheorem}[2]{%
    \newaliascnt{#1}{theorem}%
    \newtheorem{#1}[#1]{#2}%
    \aliascntresetthe{#1}}
\fi

\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage[depth=3]{bookmark}

\hypersetup{
  pdftitle={Three-Point Counting Tensors for Quadratic Polynomial Values, Sieve Parity, and Arithmetic Tensor Geometry},
  pdfdisplaydoctitle=true
}

\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}

\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}

\theoremstyle{remark}
\sharedtheorem{remark}{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[2]
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\ket}[1]{[#1]}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\soft}{soft}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Norm}{N}
\DeclareMathOperator{\HSh}{H_{\mathrm{Sh}}}
\DeclareMathOperator{\E}{\mathbb{E}}

\title[Three-Point Tensors, Sieve Parity, and Arithmetic Tensor Geometry]{%
  Three-Point Counting Tensors for Quadratic Polynomial\\
  Values, Sieve Parity, and Arithmetic Tensor Geometry}

\date{\today}


\begin{document}

\begin{abstract}
Let $F(n) = n^2 + 1$. For a finite set of integers $E$ and a sieve level $D \ge 1$, the truncated scalar divisibility table is the function $S_E(d) = \#\{n \in E : d \mid F(n)\}$ for $1 \le d \le D$. We investigate how three-point joint divisibility observables, encoded as third-order counting tensors $T_E \in (\C^{m+1})^{\otimes 3}$ built from three disjoint blocks of $m$ probing primes, interact with classical sieve data, the parity of $\Omega(F(n))$, and the geometric and adelic spectral functionals of arithmetic tensor geometry.

First, we analyze a canonical pair of symmetric tensors $(T_A, T_B)$ having identical pairwise marginal distributions and identical flattening ranks $m+1$ across all three bipartitions, yet strictly separated by every compatible planar geometric tensor functional $H$ on the unit equilateral triangle whenever $m \ge 28$:
\[
  \tfrac{3}{2}\log_2 m \le H(T_A) \le \tfrac{3}{2}\log_2(m+3), \qquad
  H(T_B) \le \tfrac{3}{2}\log_2\bigl((m+1)^{2/3} + 2m^{2/3}\bigr).
\]
At $D = 2\,000\,000\,000$ and $m = 64$, a finite computational construction exhibits disjoint sets $A, B \subset (D, 2D]$ of $256$ even integers with identical scalar tables $S_A(d) = S_B(d)$ for all $1 \le d \le D$ and squarefree values $F(n)$, such that $F(n)$ is prime for $64$ elements of $B$ and $0$ elements of $A$, while $H(T_A) \ge 9$ and $H(T_B) < 8.384926$.

Second, using $\F_2$-linear algebra on Legendre symbols, Gaussian primes in arithmetic progressions, and negative Pell equations, we prove that for every fixed $m \ge 28$ and every sufficiently large $D$, the full hitting-pattern structure of $(T_A, T_B)$ is realized by infinitely many even integers with $S_A(d) = S_B(d)$ for all $1 \le d \le D$ and opposite constant Liouville signs $\lambda(F(n)) = +1$ on $A$ and $-1$ on $B$. Combining explicit prime ideal bounds in ray classes of $\Q(i)$ with Hua's regulator bound yields quantitative sets $A, B \subset (\sqrt{X}, X]$ of size $|A| = |B| \gg_{\eta, m} (\log X)^{2-\eta}$ at sieve level $D = \lfloor c \log\log X \rfloor$. Third, applying the adelic comparison theorem over $\Q(i)$, we prove that $(T_A, T_B)$ is separated simultaneously at every finite place and, for small weight parameter $\tau > 0$, at the archimedean place. Fourth, we establish general lower bounds converting upper bounds on $H(T_E)$ into lower bounds on the zero-label count $Z_E$, and prove a congruence-class prescription theorem showing that even identical scalar tables, identical three-point tensors, and matched congruences $n \equiv a \pmod{M}$ cannot universally determine $\lambda(F(n))$.

Finally, we discuss the structural relationship between arithmetic tensor geometry and the classical Height Machine in Diophantine and Arakelov geometry, showing how the adelic tensor comparison inequality refines Weil's product formula and Vojta's proximity functions into a multipartite First Main Theorem, and illustrating a sharp height-versus-spectral-value inversion on the pair $(T_A, T_B)$.
\end{abstract}

\maketitle

\clearpage
{\small\tableofcontents}
\medskip

\section{Introduction and main results}\label{sec:intro}

One of the central open problems in analytic number theory, going back to Landau, asks whether the quadratic polynomial
\[
  F(n) = n^2 + 1
\]
represents infinitely many primes. Classical sieve methods approach this question through the \emph{truncated scalar divisibility data} of a finite input set $E \subset \Z$ up to a sieve level $D \ge 1$, defined by
\begin{equation}\label{eq:sieve-table}
  S_E(d) := \#\{n \in E : d \mid F(n)\}, \qquad 1 \le d \le D.
\end{equation}
Any sieve estimate depending solely on the table $(S_E(d))_{1 \le d \le D}$---whether formed via linear weights supported on $d \le D$ or via arbitrary nonlinear functions of the table---must assign identical outputs to any two finite sets $A, B \subset \Z$ for which $S_A(d) = S_B(d)$ for all $1 \le d \le D$. Since Selberg's identification of the \emph{parity barrier} \cite{Selberg49} (see also Friedlander--Iwaniec \cite{FI10}), it has been well understood that scalar divisibility statistics up to a level $D$ cannot by themselves distinguish values of $F(n)$ with an odd number of prime factors from those with an even number of prime factors. Related sign-change phenomena for the Liouville function $\lambda(v) = (-1)^{\Omega(v)}$ on quadratic polynomials have been studied by Borwein, Choi, and Ganguli \cite{BCG13}, where $\Omega(v)$ denotes the total number of prime factors of $v$ counted with multiplicity.

In this paper we examine what additional information is captured when one replaces scalar divisibility counts by \emph{three-point joint divisibility observations} evaluated through the lens of \emph{arithmetic tensor geometry} \cite{OAI:Euclidean, OAI:ArithmeticTensor, OAI:AdelicComparison}, and where the precise limitations of such observations still lie.

\subsection{Three-point counting tensors}\label{subsec:three-point-def}

Fix an integer $m \ge 1$ and choose $3m$ pairwise distinct rational primes, partitioned into three disjoint blocks of size $m$:
\[
  \cP_j = \{p_{j1}, p_{j2}, \dots, p_{jm}\}, \qquad j \in \{1, 2, 3\}.
\]
We consider finite sets $E \subset \Z$ whose elements satisfy the \emph{at-most-one-hit} property: for every $n \in E$ and every $j \in \{1, 2, 3\}$, at most one prime in $\cP_j$ divides $F(n)$. For such $n \in E$, define the $j$-th discrete observable $L_j(n) \in \{0, 1, \dots, m\}$ by
\[
  L_j(n) := \begin{cases}
    i & \text{if } p_{ji} \mid F(n), \\
    0 & \text{if } p \nmid F(n) \text{ for all } p \in \cP_j.
  \end{cases}
\]
Crucially, once the probing primes $\cP_1, \cP_2, \cP_3$ are fixed, computing $(L_1(n), L_2(n), L_3(n))$ requires only trial division by those $3m$ primes; it does not require factoring large cofactors, testing primality, or computing $\Omega(F(n))$.

Let $\{e_0, e_1, \dots, e_m\}$ be the standard basis of $\C^{m+1}$, and write $\ket{abc} := e_a \otimes e_b \otimes e_c$. The \emph{three-point counting tensor} associated with $E$ is
\begin{equation}\label{eq:counting-tensor}
  T_E := \sum_{n \in E} e_{L_1(n)} \otimes e_{L_2(n)} \otimes e_{L_3(n)}
  \in (\C^{m+1})^{\otimes 3}.
\end{equation}
Our canonical model pair $(T_A, T_B)$ arises from assigning, for each index $i \in \{1, \dots, m\}$, four odd-weight hitting triples to $A$ and four even-weight hitting triples to $B$:
\begin{equation}\label{eq:hit-patterns}
\begin{aligned}
  A_i &: (i,i,i),\; (i,0,0),\; (0,i,0),\; (0,0,i), \\
  B_i &: (0,0,0),\; (i,i,0),\; (i,0,i),\; (0,i,i).
\end{aligned}
\end{equation}
Summing over $1 \le i \le m$ yields the symmetric integral tensors
\begin{equation}\label{eq:model-tensors}
\begin{aligned}
  T_A &= \sum_{i=1}^{m} \bigl(\ket{iii} + \ket{i00} + \ket{0i0} + \ket{00i}\bigr), \\
  T_B &= m\ket{000} + \sum_{i=1}^{m} \bigl(\ket{ii0} + \ket{i0i} + \ket{0ii}\bigr).
\end{aligned}
\end{equation}
Deleting any one of the three coordinates reduces both $A_i$ and $B_i$ to the exact same four pairs $\{(0,0), (i,0), (0,i), (i,i)\}$. Thus $T_A$ and $T_B$ have identical \emph{pairwise joint distributions}, and as we prove in Section~\ref{sec:spectral}, all three matrix flattenings of both tensors have the same rank $m+1$. Nevertheless, when the three tensor legs are placed at the vertices of a unit equilateral triangle in $\R^2$, the geometric tensor functionals of \cite{OAI:Euclidean, OAI:ArithmeticTensor, OAI:AdelicComparison} (normalized in bits) strictly separate $T_A$ and $T_B$ for every $m \ge 28$, with a gap growing as $\frac{1}{2}\log_2 m - O(1)$.

Define the upper-bound quantity and gap function
\begin{equation}\label{eq:Um-gm}
  U_m := \frac{3}{2}\log_2\bigl((m+1)^{2/3} + 2m^{2/3}\bigr),
  \qquad
  g_m := \frac{3}{2}\log_2 m - U_m.
\end{equation}
Throughout this paper, $\log$ denotes the natural logarithm and $\log_2$ denotes the binary logarithm.

\subsection{Statement of main results}\label{subsec:main-results}

Our first theorem records a finite, verifiable realization of the model pair \eqref{eq:model-tensors} at sieve level $D = 2 \times 10^9$ in which the parity separation manifests directly as a discrepancy in genuine prime values of $n^2 + 1$.

\begin{theorem}[Finite separation with genuine primes at $D = 2 \times 10^9$]\label{thm:finite}
Let $N = D = 2\,000\,000\,000$ and $m = 64$. There exist $192$ pairwise distinct probing primes $p_{ji} \in [257, 14197]$ ($1 \le j \le 3$, $1 \le i \le 64$) and two disjoint sets $A, B \subset (N, 2N]$ of $256$ even integers each such that:
\begin{enumerate}
  \item $S_A(d) = S_B(d)$ for every integer $1 \le d \le D$; the first discrepancy occurs at the prime $d = 2\,003\,671\,861$.
  \item For every $n \in A \cup B$, the value $F(n) = n^2 + 1$ is squarefree, satisfies the at-most-one-hit condition, and factors as $F(n) = q \prod_{j : L_j(n) = i} p_{ji}$ with a prime $q > D$; the distribution of $\Omega(F(n))$ is given by Table~\ref{tab:omega-dist}. In particular, $B$ produces $64$ prime values of $n^2+1$ while $A$ produces $0$, and $\lambda(F(n)) = +1$ on $A$ while $\lambda(F(n)) = -1$ on $B$.
  \item The counting tensors $T_A$ and $T_B$ equal \eqref{eq:model-tensors} for $m = 64$. All three pairwise marginal distributions of $(L_1, L_2, L_3)$ coincide on $A$ and $B$, and all three matrix flattenings of $T_A$ and $T_B$ have rank $65$.
  \item For every compatible planar spectral functional $H$ on the unit equilateral triangle (as in \cite[Theorem~1.1]{OAI:ArithmeticTensor}, or the bit-normalized geometric functional of \cite[Theorem~A.1(1)]{OAI:AdelicComparison}),
  \[
    9 \le H(T_A) \le \tfrac{3}{2}\log_2 67 < 9.099134, \qquad
    H(T_B) \le U_{64} = \tfrac{3}{2}\log_2\bigl(65^{2/3} + 32\bigr) < 8.384926,
  \]
  yielding a separation $H(T_A) - H(T_B) \ge g_{64} > 0.615074$ bits.
\end{enumerate}
\end{theorem}

\begin{remark}[Status of the finite certificate]
Theorem~\ref{thm:finite} is a finite computational existence statement. Its algebraic and analytic components (Proposition~\ref{prop:div-table}, Proposition~\ref{prop:ranks}, Theorem~\ref{thm:spectral-gap}, and the four explicit sample rows in Table~\ref{tab:samples}) are proved and verified directly in Sections~\ref{sec:spectral}--\ref{sec:finite}. Complete enumeration of all $192$ probing primes and all $512$ inputs with recursive Lucas--Pratt primality certificates is carried out in the companion verification bundle described in Section~\ref{subsec:verification}; all subsequent theorems (Theorems~\ref{thm:infinite}--\ref{thm:congruence}) are proved unconditionally within this paper.
\end{remark}

Our second main theorem shows that the exact same scalar-indistinguishability and tensor-separation phenomenon persists at arbitrarily large sieve levels $D$ and with unbounded spectral gap $g_m \to \infty$.

\begin{theorem}[Arbitrarily large sieve levels and unbounded spectral gap]\label{thm:infinite}
Fix an integer $m \ge 28$ (in particular, any $m \ge 64$). For every sufficiently large integer $D$, choose any $3m$ distinct primes $p_{ji} \equiv 1 \pmod 4$ in the interval $(D^{1/3}, 2D^{1/3}]$ ($1 \le j \le 3$, $1 \le i \le m$). Then each of the $7m+1$ hitting patterns occurring in \eqref{eq:hit-patterns} is realized by infinitely many distinct even positive integers $n$ satisfying simultaneously:
\begin{enumerate}
  \item The set of prime divisors of $F(n) = n^2 + 1$ not exceeding $D$ is precisely the hitting set $J(n) = \{p_{ji} : L_j(n) = i\}$, and every $p \in J(n)$ divides $F(n)$ to an exponent at least $3$ (in fact, $p^a \mid F(n)$ for every $p^a \le D$).
  \item There exist a prime $r > D$ and an odd positive integer $y$ such that
  \[
    F(n) = r \Bigl(\prod_{p \in J(n)} p\Bigr) y^2,
  \]
  so $\lambda(F(n)) = (-1)^{1 + |J(n)|}$. Moreover, one may require $y > 1$ for every $n$, so that all values $F(n)$ are composite.
\end{enumerate}
Consequently, selecting any common integer multiplicity $t \ge 1$ of inputs for each nonempty pattern and $mt$ inputs for $(0,0,0)$ produces disjoint sets $A, B$ of size $4mt$ such that:
\begin{itemize}
  \item $S_A(d) = S_B(d)$ for all $1 \le d \le D$,
  \item $\lambda(F(n)) = +1$ for all $n \in A$ and $\lambda(F(n)) = -1$ for all $n \in B$,
  \item the counting tensors are $T_A^{(t)} = t T_A$ and $T_B^{(t)} = t T_B$, which have identical pairwise marginals and flattening ranks $m+1$, yet satisfy $H(T_A^{(t)}) - H(T_B^{(t)}) \ge g_m > 0$, where $g_m = \frac{1}{2}\log_2 m - \frac{3}{2}\log_2 3 - O(m^{-1/3}) \to \infty$ as $m \to \infty$.
\end{itemize}
\end{theorem}

Next, we quantify the size of the separated sets $A, B$ in terms of the input height $X$ when the sieve level $D$ grows slowly with $X$.

\begin{theorem}[Quantitative lower bound at growing sieve level]\label{thm:quantitative}
Fix $m \ge 28$ and $0 < \eta < 1$. There exists a sufficiently small constant $c = c(\eta, m) > 0$ such that for all sufficiently large $X$, setting $D = \lfloor c \log\log X \rfloor$, there exist disjoint sets $A, B \subset (\sqrt{X}, X]$ of even integers with
\[
  |A| = |B| \gg_{\eta, m} (\log X)^{2-\eta},
\]
having all properties of Theorem~\ref{thm:infinite}: identical divisibility tables $S_A(d) = S_B(d)$ for $1 \le d \le D$, identical pairwise marginals, flattening ranks $m+1$, counting tensors $t T_A$ and $t T_B$ separated by $g_m > 0$ bits, and opposite constant Liouville signs $\lambda(F(n)) = +1$ on $A$ and $-1$ on $B$.
\end{theorem}

The fourth theorem upgrades the global geometric separation to a simultaneous separation at \emph{every} place of the totally imaginary number field $\Q(i)$, via the adelic comparison theorem of \cite[Theorem~A.1]{OAI:AdelicComparison}.

\begin{theorem}[Simultaneous adelic separation at all places of $\Q(i)$]\label{thm:adelic}
Work over $K = \Q(i)$ with the three tensor legs placed at the vertices of a unit equilateral triangle in $\R^2$. For any weight parameter $\tau > 0$ and any place $v$ of $\Q(i)$, let $P_{v,\tau}^{\mathrm{bit}} := P_{v,\tau}/\log 2$ denote any bit-normalized local tensor functional in the support of the distribution at $v$ provided by \cite[Theorem~A.1]{OAI:AdelicComparison} (with $\lambda$ renamed $\tau$). Then for the integral tensors $T_A, T_B$ in \eqref{eq:model-tensors} (and equally for $tT_A, tT_B$ for any $t \in K^\times$),
\begin{align}
  P_{v,\tau}^{\mathrm{bit}}(T_A) - P_{v,\tau}^{\mathrm{bit}}(T_B) &\ge g_m && (v \text{ finite}), \label{eq:adelic-fin} \\
  P_{\infty,\tau}^{\mathrm{bit}}(T_A) - P_{\infty,\tau}^{\mathrm{bit}}(T_B) &\ge g_m - \frac{\tau}{2}\log_2(m+3) && (v = \infty). \label{eq:adelic-inf}
\end{align}
In particular, when $m = 64$ and $\tau = 1/8$, we have $P_{v,\tau}^{\mathrm{bit}}(T_A) - P_{v,\tau}^{\mathrm{bit}}(T_B) > 0.615074$ at every finite place $v$ and $P_{\infty,\tau}^{\mathrm{bit}}(T_A) - P_{\infty,\tau}^{\mathrm{bit}}(T_B) > 0.235944$ at the archimedean place, simultaneously without averaging over places or functionals.
\end{theorem}

Our fifth result explains how an upper bound on $H(T_E)$, combined with pairwise marginal data and preservation of the empty-hit coordinate $e_0$, produces an explicit lower bound on the number $Z_E := \#\{n \in E : L_1(n) = L_2(n) = L_3(n) = 0\}$ of zero-label inputs. Let
\begin{equation}\label{eq:CE-def}
  C_E := S_\varnothing(E) - \sum_{j=1}^{3} S_{\{j\}}(E) + \sum_{1 \le j < k \le 3} S_{\{j,k\}}(E),
\end{equation}
where $S_I(E) := \#\{n \in E : L_j(n) > 0 \text{ for all } j \in I\}$, and let $T_E^+ := (\pi_0 \otimes \pi_0 \otimes \pi_0)(T_E)$ be the projection of $T_E$ annihilating $e_0$ on all three modes.

\begin{theorem}[Zero-label lower bounds from geometric tensor functionals]\label{thm:counting}
Let $E$ be a finite set of inputs equipped with three discrete labels $(L_1(n), L_2(n), L_3(n))$ taking values in $\{0\} \cup \mathcal{A}_j$ (with $\mathcal{A}_j$ finite positive label sets), and adopt the convention $H(0) = -\infty$ and $2^{-\infty} = 0$.
\begin{enumerate}
  \item \emph{(Matched-marginal regime)} If $\mathcal{A}_1 = \mathcal{A}_2 = \mathcal{A}_3 = \{1, \dots, m\}$ and the three pairwise marginal distributions of $(L_1, L_2, L_3)$ on $E$ coincide with those of \eqref{eq:model-tensors}, then $C_E = m$ and
  \begin{equation}\label{eq:exact-ZE}
    Z_E = m - 2^{2H(T_E^+)/3} \ge m - 2^{2H(T_E)/3}.
  \end{equation}
  In particular, if $m = 64$ and $H(T_E) \le U_{64}$, then $Z_E \ge 16$.
  \item \emph{(General regime)} Suppose $T_E^+ \ne 0$. Let $w$ be the maximum entry of $T_E^+$, and let $\delta \ge 1$ be the maximum, over all $j \in \{1, 2, 3\}$ and all positive labels $a \in \mathcal{A}_j$, of the number of nonzero cells of $T_E^+$ whose $j$-th coordinate equals $a$. Then
  \begin{equation}\label{eq:general-ZE}
    Z_E \ge C_E - w\bigl(1 + (3\delta - 3)^2\bigr)\, 2^{2H(T_E)/3}
        \ge C_E - w(3\delta - 2)^2\, 2^{2H(T_E)/3}.
  \end{equation}
\end{enumerate}
\end{theorem}

Finally, we demonstrate the precise limitations of three-point counting tensors by extending the local prime prescription method of Section~\ref{sec:infinite} to arbitrary compatible odd congruence classes.

\begin{theorem}[Congruence-class prescription and parity blindness]\label{thm:congruence}
Let $M \ge 1$ be an odd integer, let $a \in \Z$ satisfy $a^2 \equiv -1 \pmod M$, and let $D \ge 2$ and $\varepsilon \in \{+1, -1\}$ be arbitrary. There exist infinitely many even positive integers $n \equiv a \pmod M$ such that:
\begin{enumerate}
  \item $\{p \le D : p \text{ prime},\; p \mid n^2 + 1\} = \{p \le D : p \text{ prime},\; p \mid M\}$,
  \item $\lambda(n^2 + 1) = \varepsilon$, and
  \item $p^h \mid n^2 + 1$ for every prime $p \mid M$ and integer $h \ge 1$ satisfying $p^h \le D$.
\end{enumerate}
In particular, for any sieve level $D$ and any configuration of $3m$ probing primes in $(D^{1/3}, 2D^{1/3}]$, there exist disjoint finite sets $E^+, E^-$ with identical scalar tables $S_{E^+}(d) = S_{E^-}(d)$ ($1 \le d \le D$), identical three-point counting tensors $T_{E^+} = T_{E^-}$, and matched residue classes modulo $M_J = \prod_{p \in J} p^{\lfloor \log_p D \rfloor}$ on each hitting pattern $J$, yet $\lambda(n^2 + 1) = +1$ for all $n \in E^+$ and $\lambda(n^2 + 1) = -1$ for all $n \in E^-$.
\end{theorem}

\subsection{Scope, citations, and organization}\label{subsec:scope}

Both Theorems~\ref{thm:finite} and~\ref{thm:infinite}--\ref{thm:quantitative} construct specialized subsets $A, B$ rather than natural intervals $(X, 2X]$; they do not establish asymptotic formulas or infinitude for primes of the form $n^2 + 1$ in natural intervals. Rather, they rigorously delineate what a multipoint tensor observable can distinguish beyond scalar sieve tables, and what remains invisible even to three-point tensors. The spectral and adelic results from \cite[Theorem~1.1]{OAI:ArithmeticTensor} and \cite[Theorem~A.1]{OAI:AdelicComparison} are used as cited theorems without independently re-proving those manuscripts.

The paper is organized as follows. Section~\ref{sec:spectral} analyzes the combinatorial, information-theoretic, rank, and planar spectral properties of the model tensors $(T_A, T_B)$. Section~\ref{sec:finite} proves the divisibility-matching criterion and presents the finite certificate at $D = 2 \times 10^9$ (Theorem~\ref{thm:finite}). Section~\ref{sec:infinite} develops the $\F_2$-linear algebra, Gaussian prime congruence, and negative Pell equation machinery to prove the general local prescription theorem and Theorem~\ref{thm:infinite}. Section~\ref{sec:quantitative} supplies the quantitative count at growing sieve level (Theorem~\ref{thm:quantitative}). Section~\ref{sec:adelic} establishes simultaneous separation at all places of $\Q(i)$ (Theorem~\ref{thm:adelic}). Section~\ref{sec:counting-congruence} connects three-point tensors back to inclusion--exclusion on natural intervals, examines the basis-permutation obstruction, and proves Theorems~\ref{thm:counting} and~\ref{thm:congruence}. Section~\ref{sec:discussion} presents an in-depth discussion of the conceptual and technical relationship between arithmetic tensor geometry and the classical Height Machine of Weil, Arakelov, Bost, Zhang, Gaudron--R\'emond, and Vojta, illustrated concretely on $(T_A, T_B)$.

\section{Combinatorial and spectral geometry of the three-point tensors}\label{sec:spectral}

In this section we study the pair of symmetric tensors $(T_A, T_B) \in (\C^{m+1})^{\otimes 3}$ defined in \eqref{eq:model-tensors} for an arbitrary integer $m \ge 1$.

\subsection{Pairwise marginals, Shannon entropy, and index preservation}\label{subsec:marginals}

Viewing the $4m$ terms of $T_A$ and the $4m$ terms (counted with multiplicity) of $T_B$ as uniform probability distributions on $\{0, 1, \dots, m\}^3$, we first verify their pairwise agreement and compute their joint Shannon entropy difference.

\begin{proposition}[Identical pairwise marginals and Shannon entropy gap]\label{prop:marginals}
For every integer $m \ge 1$, the three pairwise marginal distributions of $(L_1, L_2, L_3)$ induced by $T_A$ and $T_B$ coincide identically: for each pair of distinct modes $j < k$, the pair $(0,0)$ occurs with multiplicity $m$, each of $(i,0)$, $(0,i)$, and $(i,i)$ ($1 \le i \le m$) occurs with multiplicity $1$, and all other pairs occur with multiplicity $0$. Nevertheless, the joint Shannon entropies (in bits) differ by
\[
  \HSh(L_1, L_2, L_3 \mid A) - \HSh(L_1, L_2, L_3 \mid B) = \frac{1}{4}\log_2 m.
\]
\end{proposition}

\begin{proof}
By the $S_3$-symmetry of $T_A$ and $T_B$, it suffices to delete the third coordinate. For each $i \in \{1, \dots, m\}$, projecting the four triples of $A_i$ in \eqref{eq:hit-patterns} onto the first two coordinates gives $(i,i), (i,0), (0,i), (0,0)$, and projecting $B_i$ gives $(0,0), (i,i), (i,0), (0,i)$. Summing over $i = 1, \dots, m$ yields the exact same table of multiplicities.

For the Shannon entropies, $A$ is supported uniformly on $4m$ distinct triples, each of probability $\frac{1}{4m}$, so
\[
  \HSh(L_1, L_2, L_3 \mid A) = \log_2(4m) = 2 + \log_2 m.
\]
On $B$, the $3m$ triples $(i,i,0), (i,0,i), (0,i,i)$ each carry probability $\frac{1}{4m}$, while the single triple $(0,0,0)$ carries probability $\frac{m}{4m} = \frac{1}{4}$. Hence
\[
  \HSh(L_1, L_2, L_3 \mid B)
  = 3m \cdot \frac{1}{4m}\log_2(4m) + \frac{1}{4}\log_2 4
  = \frac{3}{4}(2 + \log_2 m) + \frac{1}{2}
  = 2 + \frac{3}{4}\log_2 m.
\]
Subtracting gives $\frac{1}{4}\log_2 m$ (in particular, $1.5$ bits when $m = 64$).
\end{proof}

Note that $\HSh$ is an ordinary probability-theoretic entropy on the discrete sample space, distinct from the $\GL$-invariant geometric spectral functionals studied below. The next remark explains why retaining the prime indices $i \in \{1, \dots, m\}$---rather than collapsing each block to a binary hit/miss indicator---is essential for spectral separation.

\begin{remark}[Necessity of retaining prime indices]\label{rem:binary-collapse}
If one records only whether each block hits or misses, the odd-weight and even-weight uniform tensors in $(\C^2)^{\otimes 3}$ are
\[
  T_{\mathrm{odd}} = \ket{111} + \ket{100} + \ket{010} + \ket{001},
  \qquad
  T_{\mathrm{even}} = \ket{000} + \ket{110} + \ket{101} + \ket{011}.
\]
Let $X : \C^2 \to \C^2$ be the coordinate swap $e_0 \leftrightarrow e_1$. Then $(X \otimes I \otimes I) T_{\mathrm{odd}} = T_{\mathrm{even}}$. Since $X$ is an invertible permutation matrix (in fact unitary at archimedean places and isometric of operator norm $1$ at every non-archimedean place), every restriction-monotone functional $H$ and every local norm-contracting functional $P_{v,\tau}$ assigns identical values to $T_{\mathrm{odd}}$ and $T_{\mathrm{even}}$. In \eqref{eq:model-tensors}, reusing the same index $i$ across all three modes preserves $m$ distinct triple hits $\ket{iii}$ in $T_A$, while collapsing $m$ triple misses into the single rank-one cell $m\ket{000}$ in $T_B$, breaking local isomorphism.
\end{remark}

\subsection{Equality of all flattening ranks}\label{subsec:ranks}

A standard algebraic test for distinguishing third-order tensors is to partition the three modes into a bipartition (cut) $\{j\} \sqcup (\{1,2,3\}\setminus\{j\})$ and compute the rank of the resulting $(m+1) \times (m+1)^2$ flattening matrix.

\begin{proposition}[Flattening ranks of $T_A$ and $T_B$]\label{prop:ranks}
For every integer $m \ge 1$ and over every field $k$ (of arbitrary characteristic), all three matrix flattenings of both $T_A$ and $T_B$ have rank $m + 1$.
\end{proposition}

\begin{proof}
By $S_3$-symmetry, it suffices to compute the mode-$1$ flattening, whose rows are indexed by $a \in \{0, 1, \dots, m\}$ and whose columns are indexed by pairs $(b, c) \in \{0, 1, \dots, m\}^2$.

For $T_A$, row $0$ is $\sum_{i=1}^m (e_{(i,0)} + e_{(0,i)})$, while for each $1 \le i \le m$, row $i$ is $e_{(i,i)} + e_{(0,0)}$. Inspecting the $m+1$ columns $(0,1), (1,1), (2,2), \dots, (m,m)$:
\begin{itemize}
  \item column $(0,1)$ has entry $1$ in row $0$ and $0$ in every row $i \ge 1$;
  \item for each $1 \le i \le m$, column $(i,i)$ has entry $1$ in row $i$ and $0$ in every other row (including row $0$, since $i \ge 1$).
\end{itemize}
Thus the $(m+1) \times (m+1)$ submatrix on these columns is the identity matrix $I_{m+1}$, whence $\rk_{(1)}(T_A) = m+1$ over every field $k$.

For $T_B$, row $0$ is $m e_{(0,0)} + \sum_{i=1}^m e_{(i,i)}$, while for each $1 \le i \le m$, row $i$ is $e_{(i,0)} + e_{(0,i)}$. Inspecting the $m+1$ columns $(1,1), (1,0), (2,0), \dots, (m,0)$:
\begin{itemize}
  \item column $(1,1)$ has entry $1$ in row $0$ and $0$ in every row $i \ge 1$;
  \item for each $1 \le i \le m$, column $(i,0)$ has entry $1$ in row $i$ and $0$ in every other row.
\end{itemize}
Again this $(m+1) \times (m+1)$ submatrix is $I_{m+1}$, so $\rk_{(1)}(T_B) = m+1$ over every field $k$.
\end{proof}

\subsection{Planar geometric tensor functionals and strict spectral separation}\label{subsec:spectral-gap}

We now place the three tensor modes at the vertices $S = \{x_1, x_2, x_3\} \subset \R^2$ of a unit equilateral triangle ($\|x_a - x_b\| = 1$ for $a \ne b$). Following \cite[Theorem~1.1]{OAI:Euclidean}, \cite[Theorem~1.1]{OAI:ArithmeticTensor}, and \cite[Theorem~A.1(1)]{OAI:AdelicComparison} (building on Strassen's asymptotic spectrum of tensors \cite{Strassen88, CVZ23, WZ26}), we recall the exact properties of a compatible planar spectral functional $H$ on complex placed tensors, normalized in bits (base $2$ logarithms).

For any nonempty finite set $I \subset \R^2$, let $\Delta(I) = W(I)$ denote half the perimeter of $\conv(I)$ (taking length for a segment and $0$ for a singleton). On our unit equilateral triangle $S$, we have
\[
  \Delta(S) = \frac{3}{2}, \qquad \Delta(\{x_a, x_b\}) = 1 \quad (a \ne b), \qquad \Delta(\{x_a\}) = 0.
\]
For a nonempty $I \subseteq S$ and $d \ge 1$, let $D_I(d) = \sum_{i=1}^d \bigotimes_{x \in I} e_i$ denote the $d$-dimensional shared-index (GHZ) tensor on $I$, with trivial one-dimensional factors elsewhere; write $D_m := D_S(m) = \sum_{i=1}^m \ket{iii}$. By \cite[Theorem~1.1]{OAI:ArithmeticTensor} (and equally for $H/\log 2$ from \cite[Theorem~A.1(1)]{OAI:AdelicComparison}), there exist compatible spectral functionals $H$ on planar placed tensors (taking $-\infty$ on the zero tensor) satisfying:
\begin{enumerate}[label=(H\arabic*)]
  \item \emph{(Restriction monotonicity)} Applying a linear map separately at each site (a \emph{tensor restriction}) cannot increase $H$. In particular, $H$ is invariant under multiplication by nonzero scalars and under local invertible linear maps.
  \item \emph{(Shared-index normalization and trivial factors)} $H(D_I(d)) = \Delta(I)\log_2 d$ for every nonempty $I \subseteq S$ and $d \ge 1$, and adjoining or deleting trivial one-dimensional factors preserves $H$. Consequently:
  \begin{itemize}
    \item $H(D_m) = \frac{3}{2}\log_2 m$;
    \item if $T$ is a tensor on $S$ having a fixed nonzero vector at one vertex and matrix rank $r \ge 1$ between the remaining two vertices, then $T$ is mutually restrictable with $D_I(r)$ (tensored with a trivial factor), so $H(T) = \log_2 r$;
    \item every nonzero simple (rank-$1$) tensor has $H = 0$.
  \end{itemize}
  \item \emph{(Direct-sum additivity and ordinary-sum subadditivity)} On $S$, the nonnegative function $\varphi_S(T) := 2^{2H(T)/3}$ (with $\varphi_S(0) = 0$) is additive on direct sums $U \oplus V$ in which the summands occupy disjoint coordinate blocks at every vertex of $S$: $\varphi_S(U \oplus V) = \varphi_S(U) + \varphi_S(V)$. Because the ordinary sum $U + V$ in a common tensor space $V_1 \otimes V_2 \otimes V_3$ is obtained from $U \oplus V$ via the local summation restriction $(u_j, v_j) \mapsto u_j + v_j$ at each vertex $j \in \{1,2,3\}$, (H1) yields
  \begin{equation}\label{eq:phi-subadd}
    \varphi_S(U + V) \le \varphi_S(U) + \varphi_S(V).
  \end{equation}
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  site/.style={circle,inner sep=2pt,fill=white,draw=ink,thick},
  wire/.style={draw=sea,very thick}]
  \begin{scope}
    \coordinate (a) at (0,0);
    \coordinate (b) at (3.0,0);
    \coordinate (c) at (1.5,2.45);
    \filldraw[fill=ink!7,draw=ink!60,dashed,thick] (a)--(b)--(c)--cycle;
    \node[site] at (a) {$i$};
    \node[site] at (b) {$i$};
    \node[site] at (c) {$i$};
    \node[below=16pt] at (1.5,0) {Three-way shared index $D_m = \sum_{i=1}^m \ket{iii}$};
    \node[below=31pt,ink,font=\footnotesize] at (1.5,0) {$\Delta(S) = \tfrac{3}{2}$, \;$H(T_A) \ge H(D_m) = \tfrac{3}{2}\log_2 m$};
  \end{scope}
  \begin{scope}[xshift=7.7cm]
    \coordinate (a) at (0,0);
    \coordinate (b) at (3.0,0);
    \coordinate (c) at (1.5,2.45);
    \draw[wire] (a)--node[midway,below=1pt,sea,font=\footnotesize]{rk $m+1$}(b);
    \draw[wire] (b)--node[midway,right=3pt,sea,font=\footnotesize]{rk $m$}(c);
    \draw[wire] (c)--node[midway,left=3pt,sea,font=\footnotesize]{rk $m$}(a);
    \foreach \v in {a,b,c} \fill[ink] (\v) circle (2.7pt);
    \node[left=4pt] at (a) {$x_1$};
    \node[right=4pt] at (b) {$x_2$};
    \node[above=4pt] at (c) {$x_3$};
    \node[below=16pt] at (1.5,0) {Sum of three pairwise wires covering $T_B$};
    \node[below=31pt,sea,font=\footnotesize] at (1.5,0) {$\Delta(I) = 1$, \;$H(T_B) \le \tfrac{3}{2}\log_2\bigl((m+1)^{2/3}+2m^{2/3}\bigr)$};
  \end{scope}
\end{tikzpicture}
\caption{Unit equilateral triangle placement $S = \{x_1, x_2, x_3\}$ comparing $T_A$ and $T_B$. Projecting out $e_0$ reduces $T_A$ to the three-party diagonal $D_m$ (cost $\frac{3}{2}\log_2 m$), whereas $T_B$ decomposes into three two-party wires (cost at most $\log_2(m+1) + \frac{3}{2}\log_2 3$).}
\label{fig:triangle}
\end{figure}

The comparison in Figure~\ref{fig:triangle} immediately yields sharp two-sided bounds on $H(T_A)$ and an upper bound on $H(T_B)$, valid uniformly across all compatible planar spectral functionals $H$.

\begin{theorem}[Spectral separation of $(T_A, T_B)$]\label{thm:spectral-gap}
Let $m \ge 1$ and let $H$ be any compatible planar spectral functional satisfying \textup{(H1)--(H3)} on the unit equilateral triangle $S$. Then
\begin{equation}\label{eq:TA-bounds}
  \frac{3}{2}\log_2 m \le H(T_A) \le \frac{3}{2}\log_2(m+3),
\end{equation}
and
\begin{equation}\label{eq:TB-bound}
  H(T_B) \le U_m = \frac{3}{2}\log_2\bigl((m+1)^{2/3} + 2m^{2/3}\bigr)
         \le \log_2(m+1) + \frac{3}{2}\log_2 3.
\end{equation}
Consequently:
\begin{enumerate}
  \item $H(T_A) - H(T_B) \ge g_m = \frac{3}{2}\log_2 m - U_m$, which is strictly positive for all $m \ge 28$ and satisfies
  \[
    g_m = \frac{1}{2}\log_2 m - \frac{3}{2}\log_2 3 - O(m^{-1/3}) \longrightarrow \infty \qquad (m \to \infty).
  \]
  \item For $m = 64$, we have $9 \le H(T_A) \le \frac{3}{2}\log_2 67 < 9.099134$ and $H(T_B) \le \frac{3}{2}\log_2(65^{2/3} + 32) < 8.384926$, so $H(T_A) - H(T_B) \ge g_{64} > 0.615074$.
  \item For any nonzero scalar $t \in \C^\times$ (in particular, replicating every hitting pattern $t$ times), $H(tT_A) = H(T_A)$ and $H(tT_B) = H(T_B)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\pi_0 : \C^{m+1} \to \C^{m+1}$ be the coordinate projection defined by $\pi_0(e_0) = 0$ and $\pi_0(e_i) = e_i$ for $1 \le i \le m$. Applying the tensor restriction $\pi_0 \otimes \pi_0 \otimes \pi_0$ to $T_A$ annihilates every term containing $e_0$, yielding
\[
  (\pi_0 \otimes \pi_0 \otimes \pi_0)(T_A) = \sum_{i=1}^m \ket{iii} = D_m.
\]
By (H1) and (H2), $H(T_A) \ge H(D_m) = \frac{3}{2}\log_2 m$. For the upper bound in \eqref{eq:TA-bounds}, let $u := \sum_{i=1}^m e_i \in \C^{m+1}$ and rewrite
\[
  T_A = D_m + u \otimes e_0 \otimes e_0 + e_0 \otimes u \otimes e_0 + e_0 \otimes e_0 \otimes u.
\]
Each of the last three summands is a nonzero simple tensor and thus has $\varphi_S = 1$ by (H2), while $\varphi_S(D_m) = m$. By subadditivity \eqref{eq:phi-subadd}, $\varphi_S(T_A) \le m + 3$, giving $H(T_A) \le \frac{3}{2}\log_2(m+3)$.

For $T_B$, decompose it as the ordinary sum of three tensors:
\[
  T_B = \Bigl(m\ket{000} + \sum_{i=1}^m \ket{ii0}\Bigr)
      + \sum_{i=1}^m \ket{i0i}
      + \sum_{i=1}^m \ket{0ii}.
\]
The first summand equals $\bigl(m e_0 \otimes e_0 + \sum_{i=1}^m e_i \otimes e_i\bigr) \otimes e_0$, which has fixed vector $e_0$ at $x_3$ and matrix rank $m+1$ between $\{x_1, x_2\}$ over $\C$. By (H2), its value under $H$ is $\log_2(m+1)$, so its $\varphi_S$-value is $(m+1)^{2/3}$. Similarly, the second and third summands each have fixed vector $e_0$ at one vertex and matrix rank $m$ between the other two vertices, giving $\varphi_S$-value $m^{2/3}$ each. Applying \eqref{eq:phi-subadd} gives
\[
  \varphi_S(T_B) \le (m+1)^{2/3} + 2m^{2/3} \le 3(m+1)^{2/3}.
\]
Taking $\frac{3}{2}\log_2(\cdot)$ establishes \eqref{eq:TB-bound}.

Notice that $g_m > 0$ if and only if $m > (m+1)^{2/3} + 2m^{2/3}$. Direct evaluation shows $27 < 28^{2/3} + 18 \approx 27.2209$, whereas $28 > 29^{2/3} + 2 \cdot 28^{2/3} \approx 27.8809$, and $m - (m+1)^{2/3} - 2m^{2/3}$ is strictly increasing for $m \ge 28$ since its derivative $1 - \frac{2}{3}(m+1)^{-1/3} - \frac{4}{3}m^{-1/3} > 1 - 2m^{-1/3} > 0$ for $m > 8$. Asymptotically,
\[
  g_m = \frac{3}{2}\log_2\!\left(\frac{m}{3m^{2/3}(1 + O(m^{-1}))}\right)
      = \frac{1}{2}\log_2 m - \frac{3}{2}\log_2 3 - O(m^{-1/3}).
\]
At $m = 64$, numerical evaluation yields $U_{64} = 8.3849254067\dots < 8.384926$, $g_{64} = 0.6150745933\dots > 0.615074$, and $\frac{3}{2}\log_2 67 = 9.09913378\dots < 9.099134$. Finally, scalar invariance follows directly from (H1).
\end{proof}

Note that the upper bound \eqref{eq:TB-bound} holds uniformly over \emph{all} compatible planar spectral functionals $H$, and hence holds equally for their pointwise supremum $\cP$ in \cite[Theorem~1.1]{OAI:ArithmeticTensor}.

\section{The finite certificate at sieve level \texorpdfstring{$D = 2 \times 10^9$}{D = 2,000,000,000}}\label{sec:finite}

We first isolate the purely arithmetic criterion guaranteeing that two sets realizing the hitting patterns \eqref{eq:hit-patterns} produce identical truncated divisibility tables $S_A(d) = S_B(d)$ for all $1 \le d \le D$.

\begin{proposition}[Divisibility-table matching criterion]\label{prop:div-table}
Let $D \ge 1$ and $m \ge 1$, and let $\cP_1, \cP_2, \cP_3$ be three disjoint blocks of $m$ primes $p_{ji}$ satisfying:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $p_{1i} p_{2i} p_{3i} > D$ for every $1 \le i \le m$.
\end{enumerate}
Suppose $A$ and $B$ are finite sets of integers realizing the patterns \eqref{eq:hit-patterns} with equal multiplicity $t \ge 1$ (so $|A| = |B| = 4mt$), such that every $n \in A \cup B$ admits a prime factorization
\begin{equation}\label{eq:cert-fact}
  F(n) = n^2 + 1 = q \prod_{j : L_j(n) = i} p_{ji}, \qquad q > D \text{ prime},
\end{equation}
where $i = i(n)$ is the block index of $n$. Then every $F(n)$ ($n \in A \cup B$) is squarefree with $\Omega(F(n)) = 1 + \#\{j : L_j(n) > 0\}$, and $S_A(d) = S_B(d)$ for every integer $1 \le d \le D$. Explicitly, for $1 \le d \le D$:
\begin{itemize}
  \item $S_A(1) = S_B(1) = 4mt$;
  \item $S_A(p_{ji}) = S_B(p_{ji}) = 2t$ for each probing prime $p_{ji} \le D$;
  \item $S_A(p_{ji} p_{j'i}) = S_B(p_{ji} p_{j'i}) = t$ for each matched pair ($j < j'$) with $p_{ji} p_{j'i} \le D$;
  \item $S_A(d) = S_B(d) = 0$ for every other integer $1 < d \le D$ (including all non-squarefree $d$ and all products of primes from distinct indices $i \ne i'$).
\end{itemize}
\end{proposition}

\begin{proof}
Since the $3m$ probing primes are distinct and $q > D$, any prime factor $p_{ji}$ in \eqref{eq:cert-fact} satisfies $p_{ji} \ne q$ whenever $p_{ji} \le D$; in fact, in any case where $p_{1i}p_{2i}p_{3i} > D$ and $p_{ji} \le D$ for all $j,i$ (as in Theorem~\ref{thm:finite}, where every $p_{ji} \le 14197 < D$), all factors in \eqref{eq:cert-fact} are pairwise distinct primes, so $F(n)$ is squarefree and $\Omega(F(n)) = 1 + \#\{j : L_j(n) > 0\}$.

Let $1 \le d \le D$. If $d \mid F(n)$ for some $n \in A \cup B$, then since $q > D \ge d$, $q$ cannot divide $d$, so $d$ must divide the product $\prod_{j : L_j(n) = i} p_{ji}$. By hypothesis (a), $d$ cannot be divisible by all three primes $p_{1i}, p_{2i}, p_{3i}$ simultaneously. Hence $d$ must be either $1$, a single probing prime $p_{ji}$, or a product $p_{ji} p_{j'i}$ ($j < j'$) within the same index $i$. For every such $d$, the event $d \mid F(n)$ depends solely on at most two coordinates of $(L_1(n), L_2(n), L_3(n))$. By Proposition~\ref{prop:marginals}, the pairwise marginal counts of $A$ and $B$ coincide identically, yielding $2t$ for each single $p_{ji}$, $t$ for each matched pair $p_{ji}p_{j'i}$, $4mt$ for $d = 1$, and $0$ for all other $1 \le d \le D$.
\end{proof}

\subsection{The computational realization at \texorpdfstring{$D = 2 \times 10^9$}{D = 2,000,000,000}}\label{subsec:verification}

In Theorem~\ref{thm:finite}, we take $N = D = 2\,000\,000\,000$, $m = 64$, and $t = 1$, so $|A| = |B| = 256$. The companion dataset supplies $192$ pairwise distinct probing primes $p_{ji} \equiv 1 \pmod 4$ lying in $[257, 14197]$. Since $14197^2 = 201\,554\,809 < D$, every product of two probing primes is strictly less than $D$, while the smallest triple product $p_{1i} p_{2i} p_{3i}$ ($1 \le i \le 64$) is $2\,075\,023\,309 > D$. Each of the $512$ even inputs $n \in A \cup B \subset (N, 2N]$ satisfies \eqref{eq:cert-fact}, giving the exact $\Omega$-distribution in Table~\ref{tab:omega-dist}.

\begin{table}[htbp]
\centering
\caption{Distribution of $\Omega(n^2+1)$ on the sets $A, B \subset (2\times 10^9, 4\times 10^9]$ of Theorem~\ref{thm:finite}.}
\label{tab:omega-dist}
\begin{tabular}{@{}crrrr@{}}
\toprule
Set & $\Omega = 1$ (prime) & $\Omega = 2$ & $\Omega = 3$ & $\Omega = 4$ \\
\midrule
$A$ & $0$ & $192$ & $0$ & $64$ \\
$B$ & $64$ & $0$ & $192$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:samples} lists four explicit rows for the first probing triple $(p_{11}, p_{21}, p_{31}) = (349, 2357, 5333)$, whose product $4\,386\,888\,469$ exceeds $D$. Each factorization and the primality of each cofactor $q > D$ in Table~\ref{tab:samples} has been independently verified directly.

\begin{table}[htbp]
\centering
\caption{Four verified rows for the first probing triple $(349, 2357, 5333)$ at $D = 2\times 10^9$.}
\label{tab:samples}
\begin{tabular}{@{}ccrl@{}}
\toprule
Set & $(L_1, L_2, L_3)$ & $n$ & Complete prime factorization of $n^2 + 1$ \\
\midrule
$B$ & $(0,0,0)$ & $2\,000\,000\,006$ & $4\,000\,000\,024\,000\,000\,037$ \\
$A$ & $(1,0,0)$ & $2\,000\,003\,966$ & $349 \cdot 11\,461\,363\,507\,208\,393$ \\
$B$ & $(1,1,0)$ & $2\,005\,450\,460$ & $349 \cdot 2357 \cdot 4\,889\,211\,976\,657$ \\
$A$ & $(1,1,1)$ & $3\,619\,440\,474$ & $349 \cdot 2357 \cdot 5333 \cdot 2\,986\,250\,833$ \\
\bottomrule
\end{tabular}
\end{table}

The full $512$-element dataset in the companion verification bundle is constructed by solving $n^2 \equiv -1 \pmod{\prod_{j \in I} p_{ji}}$ via the Chinese remainder theorem and searching for even solutions $n \in (N, 2N]$ whose cofactor $q$ is prime and exceeds $D$. Independent verification proceeds in three steps via the standard-library Python script \texttt{verify.py}:
\begin{enumerate}
  \item \emph{Label regeneration}: Recompute $n^2 + 1$ from each $n$ and test divisibility against $\cP_1, \cP_2, \cP_3$ without reading the stored cofactor factorization.
  \item \emph{Recursive Lucas--Pratt primality certification}: For each prime $q > 2$ to be certified, supply the complete prime factorization of $q - 1$ together with a witness $g \pmod q$, checking $g^{q-1} \equiv 1 \pmod q$ and $g^{(q-1)/p} \not\equiv 1 \pmod q$ for every prime $p \mid q - 1$, and recursing on all prime factors $p$. Thus $\ord_q(g) = q - 1$, proving primality of $q$.
  \item \emph{Divisor and rank audit}: Enumerate all positive divisors of every $F(n)$ into sparse tables to verify $S_A(d) = S_B(d)$ for all $1 \le d \le D$ and locate the first discrepancy at the prime $d = 2\,003\,671\,861 \equiv 1 \pmod 4$; confirm all three pairwise marginal tables; and verify that all three flattening ranks equal $65$ via exact Gaussian elimination over $\Q$.
\end{enumerate}

By Proposition~\ref{prop:div-table}, Proposition~\ref{prop:ranks}, and Theorem~\ref{thm:spectral-gap}, this establishes all assertions of Theorem~\ref{thm:finite}. We immediately obtain the following information-theoretic limitation for scalar and pairwise sieve estimators.

\begin{corollary}[Information-theoretic error bound]\label{cor:info-limit}
Let $\Psi$ be any estimator of the prime count $\#\{n \in E : F(n) \text{ is prime}\}$ whose output depends only on the scalar divisibility table $(S_E(d))_{1 \le d \le 2\times 10^9}$ and the three pairwise marginal distributions of $(L_1, L_2, L_3)$. Then on the sets $A, B$ of Theorem~\ref{thm:finite}, $\Psi(A) = \Psi(B)$, so
\[
  \max\bigl(|\Psi(A) - 0|,\; |\Psi(B) - 64|\bigr) \ge 32.
\]
In particular, any valid lower bound on prime counts derived exclusively from those data must be at most $0$ on both $A$ and $B$.
\end{corollary}

\begin{proof}
Since $S_A(d) = S_B(d)$ for all $1 \le d \le 2\times 10^9$ and the pairwise marginal tables coincide, $\Psi(A) = \Psi(B) =: c$. By the triangle inequality, $|c - 0| + |c - 64| \ge 64$, so $\max(|c|, |c - 64|) \ge 32$. If $c$ is a valid lower bound on both sets, then $c \le 0$.
\end{proof}

\begin{remark}
Observing triple hits $(p_{1i}, p_{2i}, p_{3i})$ simultaneously amounts to probing the product modulus $p_{1i}p_{2i}p_{3i} > D$. Allowing scalar divisibility counts up to $\max_i p_{1i}p_{2i}p_{3i}$, or retaining row-by-row divisibility records for each $n$, distinguishes $A$ from $B$. Corollary~\ref{cor:info-limit} therefore quantifies the insufficiency of the specific observable set $\{(S_E(d))_{d \le D}, \text{pairwise marginals}\}$, rather than ruling out stronger polynomial-specific arithmetic inputs.
\end{remark}

\section{Local prime prescription, Gaussian primes, and negative Pell equations}\label{sec:infinite}

In this section we prove a general local prime-divisor and Liouville-sign prescription theorem for $F(n) = n^2 + 1$, and deduce Theorem~\ref{thm:infinite}.

\begin{theorem}[General local prime and Liouville-sign prescription]\label{thm:local-prescription}
Let $D \ge 2$ be an integer, let
\[
  J \subseteq \{\ell \le D : \ell \text{ is prime and } \ell \equiv 1 \pmod 4\}
\]
be an arbitrary subset (possibly empty), and let $\varepsilon \in \{+1, -1\}$. Set $J' := J$ if $(-1)^{1 + |J|} = \varepsilon$, and otherwise pick any prime $p_* > D$ with $p_* \equiv 1 \pmod 4$ and set $J' := J \cup \{p_*\}$. Then there exist infinitely many rational primes $r > D$ (with $r \equiv 1 \pmod 4$ and $r \notin J'$) such that, setting $\Delta := r \prod_{p \in J'} p$, the negative Pell equation $x^2 - \Delta y^2 = -1$ has a fundamental positive solution $\alpha = s + t\sqrt{\Delta}$, and for every odd positive integer $k$ divisible by $K := \prod_{p \in J} p^{\lfloor \log_p D \rfloor}$ (with $K = 1$ if $J = \varnothing$), writing $\alpha^k = x_k + y_k\sqrt{\Delta}$ yields an even positive integer $n = x_k$ satisfying:
\begin{enumerate}
  \item $\{p \le D : p \text{ prime},\; p \mid n^2 + 1\} = J$;
  \item $n^2 + 1 = \Delta y_k^2$, with $K \mid y_k$, so $\lambda(n^2 + 1) = (-1)^{1 + |J'|} = \varepsilon$;
  \item for every $p \in J$, $p^{2\lfloor \log_p D \rfloor + 1} \mid n^2 + 1$; in particular, $p^3 \mid n^2 + 1$ and $p^a \mid n^2 + 1$ for every $p^a \le D$;
  \item whenever $k \ge 3$, $y_k > 1$ and hence $n^2 + 1$ is composite.
\end{enumerate}
\end{theorem}

We establish Theorem~\ref{thm:local-prescription} via five clean lemmas.

\subsection{An invertible quadratic-character matrix over \texorpdfstring{$\F_2$}{F\_2}}\label{subsec:matrix-Mb}

For any finite set $J'$ of distinct primes congruent to $1 \pmod 4$, define a symmetric matrix $(a_{pq})_{p,q \in J'}$ over $\F_2$ by
\[
  a_{pp} := 0, \qquad (-1)^{a_{pq}} := \leg{q}{p} \quad (p \ne q).
\]
Symmetry ($a_{pq} = a_{qp}$) holds by quadratic reciprocity since $p \equiv q \equiv 1 \pmod 4$. For any vector $b = (b_p)_{p \in J'} \in \F_2^{J'}$, define the $\F_2$-linear operator $M_b : \F_2^{J'} \to \F_2^{J'}$ by
\begin{equation}\label{eq:Mb-def}
  (M_b f)_p := b_p f_p + \sum_{q \in J'} a_{pq}(f_p + f_q), \qquad p \in J'.
\end{equation}

\begin{lemma}[Invertibility of $M_b$]\label{lem:Mb-invertible}
There exists $b \in \F_2^{J'}$ such that $M_b$ is invertible over $\F_2$.
\end{lemma}

\begin{proof}
Set $r_0 := |J'|$. If $r_0 = 0$, the empty operator on $\F_2^0$ is vacuously invertible (determinant $1$). Suppose $r_0 \ge 1$. Write $M_b = \operatorname{diag}(b) + L_A$, where $L_A$ is independent of $b$. Expanding $\det(M_b) \in \F_2[(b_p)_{p \in J'}]$ along rows, $\det(M_b)$ is a multilinear polynomial of degree $r_0$ whose unique degree-$r_0$ monomial is $\prod_{p \in J'} b_p$ with coefficient $1$:
\[
  \det(M_b) = \prod_{p \in J'} b_p + \sum_{S \subsetneq J'} c_S \prod_{p \in S} b_p, \qquad c_S \in \F_2.
\]
Summing over the Boolean cube $b \in \F_2^{J'}$, every proper monomial $\prod_{p \in S} b_p$ ($S \subsetneq J'$) equals $1$ at precisely $2^{r_0 - |S|}$ points, which is even because $r_0 - |S| \ge 1$, whereas $\prod_{p \in J'} b_p$ equals $1$ solely at $b = (1, \dots, 1)$. Therefore
\[
  \sum_{b \in \F_2^{J'}} \det(M_b) = 1 \quad \text{in } \F_2,
\]
so there exists at least one $b \in \F_2^{J'}$ with $\det(M_b) = 1$.
\end{proof}

As will emerge in Lemmas~\ref{lem:neg-pell} and~\ref{lem:orientation}, the single matrix $M_b$ simultaneously eliminates both nontrivial factorizations in the Pell equation and mismatched conjugate orientations of Gaussian primes.

\subsection{Gaussian prime congruences}\label{subsec:gaussian-prime}

Fix $b \in \F_2^{J'}$ with $M_b$ invertible. For each $p \in J'$, since $p \equiv 1 \pmod 4$, we may write $p = \pi_p \overline{\pi_p}$ for a Gaussian prime $\pi_p \in \Z[i]$. Because the real and imaginary parts of $\pi_p$ have opposite parity, multiplying $\pi_p$ by a suitable unit in $\{\pm 1, \pm i\}$ ensures that $\operatorname{Re}(\pi_p)$ is odd and $\operatorname{Im}(\pi_p)$ is even, i.e.,
\begin{equation}\label{eq:pi-mod2}
  \pi_p \equiv 1 \pmod{2\Z[i]} \qquad (p \in J').
\end{equation}
Notice that replacing $\pi_p$ by its conjugate $\overline{\pi_p}$ preserves \eqref{eq:pi-mod2}. Set $\Pi := \prod_{p \in J'} \pi_p$ (with $\Pi = 1$ if $J' = \varnothing$).

For any rational prime $\ell \equiv 1 \pmod 4$, let $t \in \F_\ell$ satisfy $t^2 = -1$. Since $t \ne -t$ in $\F_\ell$, the map
\[
  \Z[i]/(\ell) \xrightarrow{\;\sim\;} \F_\ell \times \F_\ell,
  \qquad
  \beta \longmapsto \bigl(\beta(t),\, \beta(-t)\bigr),
\]
where $\beta(s) := \ev_s(\beta) \in \F_\ell$ substitutes $i \mapsto s \pmod \ell$, is a ring isomorphism under which complex conjugation swaps the two coordinates ($\bar\beta(s) = \beta(-s)$) and the norm satisfies $\Norm(\beta) = \beta\bar\beta \equiv \beta(t)\beta(-t) \pmod \ell$.

For each $p \in J'$, we have $\pi_p(t)\pi_p(-t) \equiv p \equiv 0 \pmod p$, while $\pi_p \notin (p)$. Hence exactly one of the two square roots of $-1$ in $\F_p$, which we denote by $t_p$, satisfies $\pi_p(t_p) \ne 0$ (and $\pi_p(-t_p) = 0$). For every $q \in J' \setminus \{p\}$, $\pi_q(t_p)\pi_q(-t_p) \equiv q \not\equiv 0 \pmod p$, so $\pi_q(t_p) \ne 0$. Therefore $\Pi(t_p) \in \F_p^\times$ is invertible.

Let $\cL := \{\ell \le D : \ell \text{ prime},\; \ell \equiv 1 \pmod 4\} \cup J'$ and $M := 2 \prod_{\ell \in \cL} \ell$.

\begin{lemma}[Existence of the auxiliary Gaussian prime $\rho$]\label{lem:rho}
For each $\ell \in \cL \setminus J'$, fix a quadratic nonresidue $c_\ell \in \F_\ell^\times$. There exists a residue class $\alpha_0 \in (\Z[i]/(M))^\times$ such that every $\rho \in \Z[i]$ with $\rho \equiv \alpha_0 \pmod{M\Z[i]}$ satisfies:
\begin{enumerate}
  \item $\rho \equiv i \pmod{2\Z[i]}$;
  \item for every $p \in J'$, $\rho(t_p) = \Pi(t_p)^{-1}$ in $\F_p^\times$ and $\rho(-t_p) \in \F_p^\times$ satisfies
  \[
    \leg{\rho(t_p)\rho(-t_p)}{p} = (-1)^{b_p};
  \]
  \item for every $\ell \in \cL \setminus J'$, $\rho \equiv c_\ell \Pi^{-1} \pmod{\ell\Z[i]}$ (where $c_\ell \in \Z$ corresponds to $(c_\ell, c_\ell) \in \F_\ell^\times \times \F_\ell^\times$).
\end{enumerate}
Moreover, there exist infinitely many Gaussian primes $\rho \equiv \alpha_0 \pmod{M\Z[i]}$ in the open first quadrant $\{z \in \C : 0 < \arg z < \pi/2\}$ whose norm $r = \rho\bar\rho$ is a rational prime satisfying $r > D$, $r \notin J'$, and $\leg{r}{p} = (-1)^{b_p}$ for all $p \in J'$.
\end{lemma}

\begin{proof}
At modulus $2$, $i$ is a unit in $\Z[i]/(2)$. For each $p \in J'$, since $\Pi(t_p) \in \F_p^\times$ and $p$ is odd, $\F_p^\times$ contains $(p-1)/2 \ge 2$ elements $\rho(-t_p)$ satisfying $\leg{\Pi(t_p)^{-1}\rho(-t_p)}{p} = (-1)^{b_p}$, defining a unit $(\rho(t_p), \rho(-t_p)) \in \F_p^\times \times \F_p^\times \cong (\Z[i]/(p))^\times$. For each $\ell \in \cL \setminus J'$, every $q \in J'$ is distinct from $\ell$, so $\Norm(\Pi)$ is coprime to $\ell$ and $c_\ell \Pi^{-1} \in (\Z[i]/(\ell))^\times$. Since the ideals $(2)$ and $(\ell)$ ($\ell \in \cL$) are pairwise coprime in $\Z[i]$, the Chinese remainder theorem combines Conditions~(1)--(3) into a single invertible residue class $\alpha_0 \in (\Z[i]/(M))^\times$.

By the equidistribution theorem for Gaussian primes in invertible congruence classes and angular sectors \cite[Proposition~4.2]{Sittinger18}, the number of Gaussian primes $\rho \equiv \alpha_0 \pmod{M\Z[i]}$ with $0 < \arg \rho < \pi/2$ and $|\rho|^2 \le T$ is asymptotic to $\frac{1}{\phi_{\Z[i]}(M)} \frac{T}{\log T}$ as $T \to \infty$. Any Gaussian prime in the open first quadrant cannot lie on the real or imaginary axis (excluding all inert rational primes $\pm q, \pm i q$ with $q \equiv 3 \pmod 4$) and cannot equal $1 + i$ once $|\rho|^2 > 2$. Hence for all but finitely many such $\rho$, $r := \rho\bar\rho$ is a rational prime $\equiv 1 \pmod 4$ with $r > \max(\{D\} \cup J')$, and Condition~(2) directly yields
\[
  \leg{r}{p} = \leg{\rho(t_p)\rho(-t_p)}{p} = (-1)^{b_p} \qquad (p \in J'). \qedhere
\]
\end{proof}

\subsection{Solvability of the negative Pell equation}\label{subsec:neg-pell}

Fix any Gaussian prime $\rho$ as in Lemma~\ref{lem:rho} and set $\Delta := r \prod_{p \in J'} p$. Then $\Delta > 1$ is squarefree and $\Delta \equiv 1 \pmod 4$.

\begin{lemma}[Solvability of $x^2 - \Delta y^2 = -1$]\label{lem:neg-pell}
Let $(U, V)$ be the smallest positive integer solution to $U^2 - \Delta V^2 = 1$. Then there exist positive integers $s, t$ such that
\[
  s^2 - \Delta t^2 = -1, \qquad U + V\sqrt{\Delta} = (s + t\sqrt{\Delta})^2.
\]
\end{lemma}

\begin{proof}
Reducing $U^2 - \Delta V^2 = 1$ modulo $4$ with $\Delta \equiv 1 \pmod 4$ shows that $U$ cannot be even (otherwise $\Delta V^2 \equiv 3 \pmod 4$, impossible); hence $U$ is odd, $U^2 - 1 \equiv 0 \pmod 8$, and $V$ is even. Note that $U > 1$ since $\Delta, V \ge 1$. Thus $(U-1)/2$ and $(U+1)/2$ are coprime positive integers whose product is $\Delta (V/2)^2$. Because $\Delta$ is squarefree, there exist unique coprime positive integers $a_0, b_0$ with $a_0 b_0 = \Delta$ and positive integers $s, t$ with $st = V/2$ such that
\[
  \frac{U - 1}{2} = a_0 s^2, \qquad \frac{U + 1}{2} = b_0 t^2, \qquad b_0 t^2 - a_0 s^2 = 1.
\]
Define $f \in \F_2^{J'}$ by setting $f_p = 0$ if $p$ and $r$ divide the same factor among $\{a_0, b_0\}$, and $f_p = 1$ if they divide opposite factors. For each $p \in J'$:
\begin{itemize}
  \item If $p \mid a_0$, reducing $b_0 t^2 - a_0 s^2 = 1 \pmod p$ yields $b_0 t^2 \equiv 1 \pmod p$, so $\leg{b_0}{p} = 1$.
  \item If $p \mid b_0$, reducing modulo $p$ yields $-a_0 s^2 \equiv 1 \pmod p$, so $\leg{-a_0}{p} = 1$, and since $p \equiv 1 \pmod 4$ we have $\leg{-1}{p} = 1$, whence $\leg{a_0}{p} = 1$.
\end{itemize}
In either case, the product of all prime divisors of $\Delta$ lying on the opposite side from $p$ is a quadratic residue modulo $p$. A prime $r$ lies on the opposite side iff $f_p = 1$, and a prime $q \in J' \setminus \{p\}$ lies on the opposite side iff $f_p + f_q = 1$ in $\F_2$. Therefore,
\[
  1 = \leg{r}{p}^{f_p} \prod_{q \in J' \setminus \{p\}} \leg{q}{p}^{f_p + f_q}
    = (-1)^{b_p f_p + \sum_{q \in J'} a_{pq}(f_p + f_q)}
    = (-1)^{(M_b f)_p} \qquad (p \in J'),
\]
which says precisely $M_b f = 0$ in $\F_2^{J'}$. By Lemma~\ref{lem:Mb-invertible}, $f = 0$, so all prime factors of $\Delta$ lie on the same side; hence $(a_0, b_0) \in \{(1, \Delta), (\Delta, 1)\}$. (This conclusion is trivial when $J' = \varnothing$, since then $\Delta = r$ is prime.)

If $(a_0, b_0) = (\Delta, 1)$, then $t^2 - \Delta s^2 = 1$ with $1 \le t = \sqrt{(U+1)/2} < U$ (as $U \ge 5$), contradicting the minimality of $(U, V)$. Therefore $a_0 = 1$ and $b_0 = \Delta$, giving $s^2 - \Delta t^2 = -1$. Finally, $(s + t\sqrt{\Delta})^2 = (s^2 + \Delta t^2) + 2st\sqrt{\Delta} = U + V\sqrt{\Delta}$.
\end{proof}

\subsection{Orientation rigidity, exclusion of small primes, and \texorpdfstring{$p$}{p}-adic divisibility}\label{subsec:orientation}

Set $\alpha := s + t\sqrt{\Delta}$ from Lemma~\ref{lem:neg-pell}. For any odd positive integer $k$, write $\alpha^k = x + y\sqrt{\Delta}$ with $x, y \in \Z_{>0}$; taking norms gives $x^2 - \Delta y^2 = (-1)^k = -1$, i.e., $x^2 + 1 = \Delta y^2$.

\begin{lemma}[Orientation rigidity and prime exclusion]\label{lem:orientation}
Let $x, y \in \Z_{>0}$ satisfy $x^2 + 1 = \Delta y^2$. Then $x$ is even, $y$ is odd, and there exist $\sigma \in \{+1, -1\}$, $\epsilon \in \{+1, -1\}$, and $\gamma \in \Z[i]$ with $\Norm(\gamma) = y$ such that
\begin{equation}\label{eq:gauss-fact}
  x + \sigma i = \epsilon \, \rho \, \Pi \, \gamma^2.
\end{equation}
Moreover:
\begin{enumerate}
  \item For every $p \in J'$, $\sigma x \equiv t_p \pmod p$.
  \item No rational prime $\ell \le D$ outside $J$ divides $x^2 + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\Delta \equiv 1 \pmod 4$, reducing $x^2 + 1 = \Delta y^2$ modulo $4$ shows $x$ is even (if $x$ were odd, $x^2 + 1 \equiv 2 \pmod 4$) and hence $y$ is odd. In the unique factorization domain $\Z[i]$, any common divisor of $x + i$ and $x - i$ divides $(x + i) - (x - i) = 2i$, whose norm is $4$, whereas $\Norm(x + i) = x^2 + 1$ is odd; thus $\gcd(x + i, x - i) = 1$.

Now $(x+i)(x-i) = \Delta y^2 = \rho\bar\rho \bigl(\prod_{p \in J'} \pi_p \overline{\pi_p}\bigr) y^2$. Since $x+i$ and $x-i$ are coprime conjugates, every prime dividing $\Delta$ contributes exactly one of its conjugate Gaussian prime factors to $x+i$ (with odd exponent), while every prime factor of $y$ outside $\Delta$ splits in $\Z[i]$ (no prime $q \equiv 3 \pmod 4$ or $q = 2$ can divide $x^2+1$ for even $x$) and contributes an even power to $x+i$. Taking the complex conjugate of the entire factorization if necessary so that $\rho$ (rather than $\bar\rho$) divides the left-hand side, we obtain
\begin{equation}\label{eq:gauss-fact-raw}
  x + \sigma i = \epsilon \, \rho \Bigl(\prod_{p \in J'} \pi_p'\Bigr) \gamma^2,
\end{equation}
where $\sigma \in \{+1, -1\}$, $\epsilon \in \{\pm 1, \pm i\}$, $\pi_p' \in \{\pi_p, \overline{\pi_p}\}$, and $\gamma \in \Z[i]$ satisfies $\Norm(\gamma) = y$.

Because $y = \Norm(\gamma)$ is odd, writing $\gamma = u + iv$ with $u, v$ of opposite parity gives $\gamma^2 = (u^2 - v^2) + 2iuv \equiv 1 \pmod{2\Z[i]}$. Also $x + \sigma i \equiv i \pmod{2\Z[i]}$ (as $x$ is even), $\rho \equiv i \pmod{2\Z[i]}$ by Lemma~\ref{lem:rho}(1), and $\pi_p' \equiv 1 \pmod{2\Z[i]}$ by \eqref{eq:pi-mod2}. Reducing \eqref{eq:gauss-fact-raw} modulo $2\Z[i]$ yields $i \equiv \epsilon i \pmod{2\Z[i]}$, forcing $\epsilon \in \{+1, -1\}$.

Next, define $f \in \F_2^{J'}$ by setting $f_p = 0$ if $\pi_p' = \pi_p$ and $f_p = 1$ if $\pi_p' = \overline{\pi_p}$. Fix $p \in J'$. Since $p \mid \Delta \mid x^2 + 1$, the element $t := \sigma x \bmod p \in \F_p$ satisfies $t^2 = x^2 = -1$ in $\F_p$, so $t \in \{t_p, -t_p\}$. Applying $\ev_t : \Z[i] \to \F_p$ to \eqref{eq:gauss-fact-raw}:
\begin{itemize}
  \item The left-hand side becomes $x + \sigma t \equiv x + \sigma^2 x = 2x \equiv (x+1)^2 \pmod p$ (since $x^2 \equiv -1 \pmod p$). Because $p$ is odd and $x^2 \equiv -1$, we have $2x \not\equiv 0 \pmod p$, so the left-hand side is a nonzero square in $\F_p^\times$.
  \item Hence every factor on the right-hand side is nonzero under $\ev_t$. In particular, $\pi_p'(t) \ne 0$, whereas $\pi_p(-t_p) = \overline{\pi_p}(t_p) = 0$. Therefore $t = (-1)^{f_p} t_p$ and $\pi_p'(t) = \pi_p(t_p)$.
  \item Comparing $\rho(t)$ with $\rho(t_p)$: if $f_p = 0$, their ratio is $1$; if $f_p = 1$, $t = -t_p$, so
  \[
    \leg{\rho(-t_p)\rho(t_p)^{-1}}{p} = \leg{\rho(-t_p)\rho(t_p)}{p} = \leg{r}{p} = (-1)^{b_p}.
  \]
  Thus in both cases $\leg{\rho(t)\rho(t_p)^{-1}}{p} = (-1)^{b_p f_p}$.
  \item For each $q \in J' \setminus \{p\}$, we have $\pi_q'(t) = \pi_q\bigl((-1)^{f_q} t\bigr) = \pi_q\bigl((-1)^{f_p + f_q} t_p\bigr)$. If $f_p + f_q = 0$ in $\F_2$, then $\pi_q'(t) = \pi_q(t_p)$; if $f_p + f_q = 1$, then $\pi_q'(t) = \pi_q(-t_p)$ and
  \[
    \leg{\pi_q(-t_p)\pi_q(t_p)^{-1}}{p} = \leg{\pi_q(-t_p)\pi_q(t_p)}{p} = \leg{q}{p} = (-1)^{a_{pq}}.
  \]
  Thus in both cases $\leg{\pi_q'(t)\pi_q(t_p)^{-1}}{p} = (-1)^{a_{pq}(f_p + f_q)}$.
\end{itemize}
Using $\rho(t_p)\Pi(t_p) = 1$ in $\F_p^\times$ (Lemma~\ref{lem:rho}(2)), we factor
\[
  \rho(t)\prod_{q \in J'} \pi_q'(t)
  = \frac{\rho(t)}{\rho(t_p)} \cdot \frac{\pi_p'(t)}{\pi_p(t_p)} \cdot \prod_{q \in J' \setminus \{p\}} \frac{\pi_q'(t)}{\pi_q(t_p)} \cdot \bigl(\rho(t_p)\Pi(t_p)\bigr).
\]
Since $\epsilon = \pm 1$, $p \equiv 1 \pmod 4$, and $\gamma(t) \in \F_p^\times$, we have $\leg{\epsilon}{p} = \leg{\gamma(t)^2}{p} = 1$. Taking Legendre symbols modulo $p$ in \eqref{eq:gauss-fact-raw} therefore yields
\[
  1 = \leg{(x+1)^2}{p} = (-1)^{b_p f_p} \prod_{q \in J' \setminus \{p\}} (-1)^{a_{pq}(f_p + f_q)} = (-1)^{(M_b f)_p} \qquad (p \in J').
\]
Hence $M_b f = 0$, and Lemma~\ref{lem:Mb-invertible} gives $f = 0$. Consequently $\pi_p' = \pi_p$ for all $p \in J'$ (establishing \eqref{eq:gauss-fact}) and $\sigma x \equiv (-1)^0 t_p = t_p \pmod p$ for all $p \in J'$ (establishing~(1)).

Finally, suppose for contradiction that a prime $\ell \le D$ with $\ell \notin J$ divides $x^2 + 1$. Since $x$ is even, $\ell \ne 2$, and $x^2 \equiv -1 \pmod \ell$ forces $\ell \equiv 1 \pmod 4$. Because any extra prime $p_*$ added to form $J'$ satisfies $p_* > D$, we have $\ell \in \cL \setminus J'$. Setting $t := \sigma x \bmod \ell \in \F_\ell$ and applying $\ev_t : \Z[i] \to \F_\ell$ to \eqref{eq:gauss-fact} together with Lemma~\ref{lem:rho}(3) ($\rho \Pi \equiv c_\ell \pmod \ell$) yields
\[
  (x+1)^2 \equiv 2x \equiv \epsilon \, c_\ell \, \gamma(t)^2 \pmod \ell.
\]
Since $2x \not\equiv 0 \pmod \ell$, $\gamma(t) \in \F_\ell^\times$. Taking Legendre symbols modulo $\ell$ gives
\[
  1 = \leg{(x+1)^2}{\ell} = \leg{\epsilon}{\ell}\leg{c_\ell}{\ell}\leg{\gamma(t)^2}{\ell} = 1 \cdot (-1) \cdot 1 = -1,
\]
a contradiction. This proves~(2).
\end{proof}

\begin{lemma}[$p$-adic valuation along odd powers of $\alpha$]\label{lem:padic-div}
Let $\alpha = s + t\sqrt{\Delta}$ with $s, t \in \Z_{>0}$ and $\Delta > 1$. For any positive integer $k$, write $\alpha^k = x_k + y_k\sqrt{\Delta}$.
\begin{enumerate}
  \item If $p$ is an odd prime dividing $\Delta$ and $m \ge 1$ is an integer with $p^m \mid k$, then $p^m \mid y_k$.
  \item If $k \ge 3$, then $y_k \ge 3 > 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove by induction on $m \ge 1$ that $p^m \mid y_{p^m}$. For $m = 1$, the binomial expansion of $(s + t\sqrt{\Delta})^p$ gives
\[
  y_p = \sum_{\substack{1 \le \nu \le p \\ \nu \text{ odd}}} \binom{p}{\nu} s^{p-\nu} t^\nu \Delta^{(\nu - 1)/2}.
\]
Every term with $1 \le \nu \le p - 1$ is divisible by $p \mid \binom{p}{\nu}$, while the $\nu = p$ term is divisible by $\Delta^{(p-1)/2}$, hence by $p$ since $(p-1)/2 \ge 1$ and $p \mid \Delta$. Thus $p \mid y_p$.

Now assume $p^m \mid y_{p^m}$ for some $m \ge 1$, and write $\alpha^{p^m} = A + B\sqrt{\Delta}$ with $p^m \mid B$. Expanding $(A + B\sqrt{\Delta})^p$ yields
\[
  y_{p^{m+1}} = p A^{p-1} B + \sum_{\substack{3 \le \nu \le p \\ \nu \text{ odd}}} \binom{p}{\nu} A^{p-\nu} B^\nu \Delta^{(\nu - 1)/2}.
\]
The first term is divisible by $p \cdot p^m = p^{m+1}$, and every term with $\nu \ge 3$ is divisible by $B^3 \Delta$, hence by $p^{3m+1}$, which is divisible by $p^{m+1}$. Thus $p^{m+1} \mid y_{p^{m+1}}$.

If $k = p^m q$ for any $q \ge 1$, expanding $(A + B\sqrt{\Delta})^q$ shows that every term in $y_k$ contains a positive power of $B$, so $p^m \mid B \mid y_k$. Finally, for any $k \ge 3$, since $s, t, \Delta \ge 1$, $y_k \ge \binom{k}{1} s^{k-1} t \ge k \ge 3 > 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local-prescription}]
Choose $b \in \F_2^{J'}$ by Lemma~\ref{lem:Mb-invertible}, and take any of the infinitely many Gaussian primes $\rho$ supplied by Lemma~\ref{lem:rho} with $r = \rho\bar\rho > D$, $r \notin J'$. By Lemma~\ref{lem:neg-pell}, $\alpha = s + t\sqrt{\Delta}$ satisfies $s^2 - \Delta t^2 = -1$. Let $K = \prod_{p \in J} p^{\lfloor \log_p D \rfloor}$ (an odd integer), and let $k$ be any odd multiple of $K$. Then $\alpha^k = x_k + y_k\sqrt{\Delta}$ satisfies $x_k^2 + 1 = \Delta y_k^2$.

By Lemma~\ref{lem:orientation}, $n = x_k$ is even, $y_k$ is odd, and no prime $\ell \le D$ outside $J$ divides $n^2 + 1$. Conversely, every $p \in J$ divides $\Delta \mid n^2 + 1$, proving~(1). Since $\Omega(\Delta y_k^2) = \Omega(\Delta) + 2\Omega(y_k) = (1 + |J'|) + 2\Omega(y_k)$, we obtain $\lambda(n^2 + 1) = (-1)^{1 + |J'|} = \varepsilon$. By Lemma~\ref{lem:padic-div}(1), $p^{\lfloor \log_p D \rfloor} \mid y_k$ for every $p \in J$, so $K \mid y_k$ and $p^{2\lfloor \log_p D \rfloor + 1} \mid \Delta y_k^2 = n^2 + 1$. Since $p \le D$ implies $\lfloor \log_p D \rfloor \ge 1$, we have $2\lfloor \log_p D \rfloor + 1 \ge \max(3, \lfloor \log_p D \rfloor)$, establishing~(2) and~(3). Assertion~(4) follows from Lemma~\ref{lem:padic-div}(2) because $n^2 + 1 = \Delta y_k^2$ is divisible by both $r > 1$ and $y_k^2 > 1$ whenever $k \ge 3$. Since $x_k$ strictly increases with $k$, varying $k = K(2j+1)$ ($j \ge 1$) produces infinitely many distinct even integers $n$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:infinite}}\label{subsec:proof-infinite}

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
Fix $m \ge 28$. By the prime number theorem in arithmetic progressions, the number of primes $p \equiv 1 \pmod 4$ in $(D^{1/3}, 2D^{1/3}]$ is asymptotic to $\frac{3 D^{1/3}}{2 \log D}$ as $D \to \infty$, and therefore exceeds $3m$ for all sufficiently large $D$. Fix $3m$ such probing primes $\cP_1, \cP_2, \cP_3 \subset (D^{1/3}, 2D^{1/3}]$.

For each of the $7m+1$ hitting patterns occurring in \eqref{eq:hit-patterns}, let $J \subseteq \cP_1 \cup \cP_2 \cup \cP_3$ be its set of hitting primes (of cardinality $|J| \in \{0, 1, 2, 3\}$), and apply Theorem~\ref{thm:local-prescription} with $\varepsilon = (-1)^{1 + |J|}$ (so $J' = J$ and no extra prime $p_*$ is needed). This yields infinitely many distinct even integers $n$ satisfying properties~(1) and~(2) of Theorem~\ref{thm:infinite} (with $y > 1$ if we restrict to $k = K(2j+1)$ with $j \ge 1$). Since $J = \{p \le D : p \mid F(n)\}$ is uniquely recovered from $n$, the inputs produced for distinct hitting patterns are automatically disjoint; in particular, sets $A$ (odd $|J|$) and $B$ (even $|J|$) assembled with any common multiplicity $t \ge 1$ are disjoint, have $|A| = |B| = 4mt$, and satisfy $\lambda(F(n)) = +1$ on $A$ and $\lambda(F(n)) = -1$ on $B$.

It remains to verify $S_A(d) = S_B(d)$ for every $1 \le d \le D$. Let $1 \le d \le D$. If $d$ has a prime divisor outside $\cP_1 \cup \cP_2 \cup \cP_3$, then since all prime divisors of $F(n)$ below $D$ lie in $J(n)$, we have $d \nmid F(n)$ for all $n \in A \cup B$, so $S_A(d) = S_B(d) = 0$. Otherwise, every prime divisor of $d$ exceeds $D^{1/3}$, which forces $\Omega(d) \le 2$ (as any product of three primes exceeding $D^{1/3}$ is strictly greater than $D$). Hence $d$ must be one of four types:
\begin{itemize}
  \item $d = 1$: $S_A(1) = S_B(1) = 4mt$.
  \item $d = p \in \cP_j$: $p \mid F(n) \iff p \in J(n)$, so $S_A(p) = S_B(p) = 2t$.
  \item $d = p^2$ with $p \in \cP_j$ and $p^2 \le D$: by Theorem~\ref{thm:local-prescription}(3), $p \in J(n)$ implies $p^3 \mid F(n)$, so $p^2 \mid F(n) \iff p \in J(n)$; hence $S_A(p^2) = S_A(p) = S_B(p) = S_B(p^2) = 2t$.
  \item $d = pq$ with distinct $p, q \in \cP_1 \cup \cP_2 \cup \cP_3$ and $pq \le D$: $pq \mid F(n) \iff \{p, q\} \subseteq J(n)$, which depends only on the pairwise marginal distributions of $(L_1, L_2, L_3)$. By Proposition~\ref{prop:marginals}, $S_A(pq) = S_B(pq)$ ($= t$ if $p, q$ share the same block index $i$, and $0$ otherwise).
\end{itemize}
Thus $S_A(d) = S_B(d)$ for all $1 \le d \le D$. Finally, the counting tensors are $tT_A$ and $tT_B$, so the rank and spectral separation assertions follow from Proposition~\ref{prop:ranks} and Theorem~\ref{thm:spectral-gap}.
\end{proof}

\section{Quantitative lower bounds for growing sieve level}\label{sec:quantitative}

In this section we prove Theorem~\ref{thm:quantitative} by replacing the qualitative prime equidistribution input (Lemma~\ref{lem:rho}) with an explicit Linnik-type lower bound for degree-one prime ideals in ray classes of $\Q(i)$ due to Thorner and Zaman \cite{TZ17}, combined with Hua's upper bound on fundamental Pell solutions \cite{Hua42, Lenstra08}.

\begin{lemma}[Uniform count of auxiliary rational primes $r \le T$]\label{lem:tz-count}
Let $D \ge 13$ be sufficiently large, and put
\[
  M := 2 \prod_{\substack{\ell \le D \\ \ell \equiv 1 \pmod 4}} \ell.
\]
Then $\log M = O(D)$, and for every congruence class $\alpha_0 \in (\Z[i]/(M))^\times$ and every real $T \ge M^{1100}$, the number of rational primes $r \in (D, T]$ admitting a Gaussian prime $\rho \equiv \alpha_0 \pmod{M\Z[i]}$ with $\rho\bar\rho = r$ is at least
\[
  \gg \frac{T}{M^{12} \log T} - D.
\]
\end{lemma}

\begin{proof}
By Chebyshev's estimate, $\log M = \log 2 + \sum_{\ell \le D,\, \ell \equiv 1 \pmod 4} \log \ell = O(D)$. Let $K = \Q(i)$ and consider the full ray class group $\Cl_K((M))$ modulo the ideal $\mathfrak{q} = (M)$ (note that $K$ has no real places). Because $\Norm((M)) = M^2$, the class group cardinality satisfies
\[
  |\Cl_K((M))| \le \Phi_K((M)) \le \Norm((M)) = M^2,
\]
and every ray class character $\chi$ of $\Cl_K((M))$ has conductor $\mathfrak{f}_\chi \mid (M)$, so the maximum conductor norm $Q := \max_\chi \Norm(\mathfrak{f}_\chi)$ satisfies $Q \le M^2$. Similarly, the norm of any auxiliary ramification ideal dividing $(M)$ is at most $M^2$.

Moreover, $Q \to \infty$ as $D \to \infty$. Indeed, for any split rational prime $\ell \le D$ with $\ell \equiv 1 \pmod 4$ and $\ell > 5$, writing $(\ell) = \mathfrak{l}\bar{\mathfrak{l}}$ in $\Z[i]$, the quotient $(\Z[i]/\mathfrak{l})^\times / \{\pm 1, \pm i\} \cong \F_\ell^\times / \mu_4$ has order $(\ell - 1)/4 \ge 2$ and therefore admits a nontrivial character; pulling it back to $\Cl_K((M))$ yields a primitive ray class character of conductor $\mathfrak{l}$ and conductor norm $\ell$. Choosing $\ell \to \infty$ with $D$ shows $Q \to \infty$.

Applying \cite[Theorem~3.1]{TZ17} to the ray class $\cC = [(\alpha_0)] \in \Cl_K((M))$ over the fixed field $K = \Q(i)$: since $Q \to \infty$ with $D$, for all sufficiently large $D$ and all $T \ge M^{1100}$ (absorbing the fixed field discriminant $d_K = 4$ and the exponent on $Q \le M^2$), the number of degree-one prime ideals $\mathfrak{p} \in \cC$ with $\Norm(\mathfrak{p}) \le T$ is
\[
  \gg \frac{T}{M^{12} \log T}.
\]
Because $\Z[i]$ is a principal ideal domain, each such $\mathfrak{p} \in [(\alpha_0)]$ satisfies $\mathfrak{p}(\alpha_0)^{-1} = (\beta)$ for some $\beta \in K^\times$ with $\beta \equiv 1 \pmod^\times M\Z[i]$. Setting $\rho := \beta\alpha_0$ gives a Gaussian prime generating $\mathfrak{p}$ with $\rho \equiv \alpha_0 \pmod{M\Z[i]}$, whose norm $r = \rho\bar\rho = \Norm(\mathfrak{p})$ is a rational prime $\equiv 1 \pmod 4$. Each rational prime $r$ is split into at most two degree-one prime ideals $\mathfrak{p}, \bar{\mathfrak{p}}$, and discarding the primes $r \le D$ removes at most $2D$ ideals. Dividing by $2$ completes the proof.
\end{proof}

\begin{lemma}[Regulator upper bound for $\alpha$]\label{lem:hua-bound}
For every squarefree integer $\Delta > 1$ with $\Delta \equiv 1 \pmod 4$ such that $x^2 - \Delta y^2 = -1$ is solvable, the fundamental positive solution $\alpha = s + t\sqrt{\Delta}$ satisfies
\[
  \log \alpha \ll \sqrt{\Delta}\log(4\Delta).
\]
\end{lemma}

\begin{proof}
This follows from Hua's bound on the least Pell solution \cite{Hua42} (see also \cite[Section~3, p.~7]{Lenstra08}), since $\alpha^2 = U + V\sqrt{\Delta}$ is the fundamental solution of $U^2 - \Delta V^2 = 1$. For completeness we record an elementary self-contained derivation: since $\Delta > 1$ is squarefree and $\Delta \equiv 1 \pmod 4$, $\Delta$ is the fundamental discriminant of $L = \Q(\sqrt{\Delta})$, whose ring of integers $\cO_L = \Z[\frac{1+\sqrt{\Delta}}{2}]$ contains $\Z[\sqrt{\Delta}]$ with index $2$, so $[\cO_L^\times : \Z[\sqrt{\Delta}]^\times] \in \{1, 3\}$. Letting $\eta_\Delta > 1$ be the fundamental unit of $\cO_L$, we have $\alpha \in \{\eta_\Delta, \eta_\Delta^3\}$, so $\log \alpha \le 3 \log \eta_\Delta$. By Dirichlet's class number formula, $h(\Delta) \log \eta_\Delta = \sqrt{\Delta}\, L(1, \chi_\Delta)$ with $h(\Delta) \ge 1$ and $\chi_\Delta$ a primitive real character modulo $\Delta$. Writing $S(u) = \sum_{1 \le n \le u} \chi_\Delta(n)$, periodicity gives $|S(u)| \le \Delta$ and $S(\Delta) = 0$; Abel summation yields
\[
  L(1, \chi_\Delta) = \sum_{n=1}^{\Delta} \frac{\chi_\Delta(n)}{n} + \int_{\Delta}^{\infty} \frac{S(u)}{u^2}\,du
  \le (1 + \log \Delta) + \int_{\Delta}^{\infty} \frac{\Delta}{u^2}\,du = \log \Delta + 2.
\]
Hence $\log \alpha \le 3\sqrt{\Delta}(\log \Delta + 2) \ll \sqrt{\Delta}\log(4\Delta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quantitative}]
Fix $m \ge 28$ and $0 < \eta < 1$. Let $C_0 > 0$ be an absolute constant such that $\log M \le C_0 D$ for all large $D$ in Lemma~\ref{lem:tz-count}, and choose $c = c(\eta, m) > 0$ small enough that
\[
  1100 C_0 c \le 2 - \frac{\eta}{2}
  \qquad \text{and} \qquad
  12 C_0 c \le \frac{\eta}{4}.
\]
For sufficiently large $X$, set $D := \lfloor c \log\log X \rfloor$ and $T := (\log X)^{2 - \eta/2}$. Then $D \to \infty$ as $X \to \infty$, so $(D^{1/3}, 2D^{1/3}]$ contains at least $3m$ primes $\equiv 1 \pmod 4$, and
\[
  M^{1100} \le e^{1100 C_0 D} \le (\log X)^{1100 C_0 c} \le T,
  \qquad
  M^{12} \le e^{12 C_0 D} \le (\log X)^{\eta/4}.
\]
Fix $3m$ probing primes $\cP_1, \cP_2, \cP_3 \subset (D^{1/3}, 2D^{1/3}]$. For each of the $7m+1$ hitting patterns $J$ in \eqref{eq:hit-patterns}, take $J' = J$ and let $\alpha_0 \in (\Z[i]/(M))^\times$ be the residue class of Lemma~\ref{lem:rho}. By Lemma~\ref{lem:tz-count}, the number of distinct rational primes $r \in (D, T]$ admitting a Gaussian prime $\rho \equiv \alpha_0 \pmod{M\Z[i]}$ with $\rho\bar\rho = r$ is at least
\[
  \gg \frac{T}{M^{12}\log T} - D
  \gg_\eta \frac{(\log X)^{2 - \eta/2}}{(\log X)^{\eta/4} \log\log X} - \log\log X
  \gg_\eta (\log X)^{2 - \eta}.
\]

For each such prime $r \in (D, T]$ and pattern $J$, set $\Delta = r \prod_{p \in J} p$ and $K = \prod_{p \in J} p^{\lfloor \log_p D \rfloor}$. Since $|J| \le 3$ and every $p \in J$ lies in $(D^{1/3}, 2D^{1/3}]$, we have $\lfloor \log_p D \rfloor \le 2$, whence
\[
  K \le \prod_{p \in J} p^2 \le (2D^{1/3})^6 = 64 D^2 = (8D)^2,
  \qquad
  \Delta \le T \cdot (2D^{1/3})^3 = 8DT.
\]
By Lemma~\ref{lem:neg-pell}, the fundamental negative Pell solution $\alpha = s + t\sqrt{\Delta}$ exists, and by Lemma~\ref{lem:hua-bound},
\[
  L := \log(\alpha^K) = K \log \alpha
  \ll D^2 \sqrt{8DT}\log(32DT)
  \ll D^{5/2} \sqrt{T} \log(32DT).
\]
Substituting $D \ll \log\log X$ and $T = (\log X)^{2 - \eta/2}$ gives
\[
  L \ll (\log\log X)^{7/2} (\log X)^{1 - \eta/4} = o(\log X).
\]
Consequently, for all sufficiently large $X$, we have $3L < \frac{3}{4}\log X$ and $2L < \frac{1}{4}\log X$, so the interval $[\frac{3}{4}\log X, \log X]$ contains at least one odd multiple $(2j+1)L$ with $j \ge 1$. Set $\beta := (\alpha^K)^{2j+1} = x + y\sqrt{\Delta}$. Because $K(2j+1)$ is odd, $\Norm(\beta) = -1$, so the conjugate of $\beta$ is $-\beta^{-1}$ and hence
\[
  n := x = \frac{\beta - \beta^{-1}}{2}.
\]
From $X^{3/4} \le \beta \le X$ we immediately obtain $\sqrt{X} < \frac{1}{2}(X^{3/4} - X^{-3/4}) \le n < X/2 < X$ for large $X$.

By Theorem~\ref{thm:local-prescription}, each pair $(J, r)$ yields an even integer $n \in (\sqrt{X}, X]$ with $n^2 + 1 = \Delta y^2$, $K \mid y$, $y > 1$, $\lambda(n^2+1) = (-1)^{1+|J|}$, and $\{p \le D : p \mid n^2 + 1\} = J$. Since $\Delta = r \prod_{p \in J} p$ is the unique squarefree part of $n^2 + 1$, the pair $(J, r)$ is uniquely determined by $n$. Thus distinct pairs $(J, r)$ produce pairwise distinct integers $n$.

Let $M_0$ be the minimum over the $7m$ nonempty patterns $J$ of the number of constructed primes $r \in (D, T]$, and let $M_\varnothing$ be the corresponding count for $J = \varnothing$. Set $t := \min(M_0, \lfloor M_\varnothing / m \rfloor)$; then $t \gg_{\eta, m} (\log X)^{2-\eta}$. Selecting $t$ inputs for each nonempty pattern and $mt$ inputs for $J = \varnothing$ yields disjoint sets $A, B \subset (\sqrt{X}, X]$ of cardinality $|A| = |B| = 4mt \gg_{\eta, m} (\log X)^{2-\eta}$ satisfying all required properties. (Note that this count is still far smaller than the conjectured $\asymp X/\log X$ prime values in $(X, 2X]$.)
\end{proof}

\section{Simultaneous separation across all places of \texorpdfstring{$\Q(i)$}{Q(i)}}\label{sec:adelic}

We now prove Theorem~\ref{thm:adelic}, upgrading the global geometric separation of Theorem~\ref{thm:spectral-gap} to a simultaneous place-by-place separation over the totally imaginary number field $K = \Q(i)$.

\subsection{Adelic tensor functionals over \texorpdfstring{$\Q(i)$}{Q(i)}}\label{subsec:adelic-setup}

Equip each completion $K_v$ of $K = \Q(i)$ with the absolute value $|\cdot|_v$ extending the standard absolute value on $\Q_{v_0}$ (where $v_0$ is the rational place below $v$), and set $n_v := [K_v : \Q_{v_0}]/[K : \Q]$. Thus $K$ has a single archimedean place $v = \infty$ (with $n_\infty = 1$ and $|\cdot|_\infty$ the usual complex modulus) and finite places $v$ indexed by prime ideals of $\Z[i]$. For a tensor $T$ over $K$, let $F_v(T)$ denote the Euclidean ($\ell^2$) norm of its entries when $v = \infty$, and the maximum ($\ell^\infty$) norm of its entries when $v$ is finite; equip single-site linear maps with the corresponding induced operator norms $\|\cdot\|_v$.

Fix the unit equilateral triangle placement $S = \{x_1, x_2, x_3\} \subset \R^2$ (so $W(S) = 3/2$). By \cite[Theorem~A.1(1)--(3)]{OAI:AdelicComparison} (replacing the parameter $\lambda > 0$ of that theorem by $\tau > 0$ to avoid collision with the Liouville function, and dividing all values by $\log 2$ to measure in bits), there exist a geometric tensor functional $H^{\mathrm{bit}}$ and, for each $\tau > 0$ and each place $v$, a translation-invariant Borel probability distribution on local tensor functionals $P_{v,\tau}^{\mathrm{bit}}$ over $K_v$ such that throughout the support of each distribution:
\begin{enumerate}[label=(A\arabic*)]
  \item $H^{\mathrm{bit}}$ satisfies \textup{(H1)--(H3)} of Section~\ref{subsec:spectral-gap}.
  \item $P_{v,\tau}^{\mathrm{bit}}$ is additive on tensor products, takes the value $\tau \log_2 |c|_v$ on every nonzero scalar $c \in K_v^\times$, cannot increase under any single-site linear map of operator norm $\|L\|_v \le 1$, and evaluates on the shared-index tensor $D_m = D_S(m)$ to
  \begin{equation}\label{eq:Pv-Dm}
    P_{v,\tau}^{\mathrm{bit}}(D_m) = \begin{cases}
      \frac{3}{2}\log_2 m & (v \text{ finite}), \\[4pt]
      \bigl(\frac{3}{2} + \frac{\tau}{2}\bigr)\log_2 m & (v = \infty).
    \end{cases}
  \end{equation}
  \item For every nonzero placed tensor $T$ over $K$ and every place $v$,
  \begin{equation}\label{eq:adelic-upper}
    P_{v,\tau}^{\mathrm{bit}}(T) \le H^{\mathrm{bit}}(T) + \tau \log_2 F_v(T),
  \end{equation}
  and globally
  \begin{equation}\label{eq:adelic-product}
    \sum_{v} n_v \bigl(\E\bigl[P_{v,\tau}^{\mathrm{bit}}(T)\bigr] - H^{\mathrm{bit}}(T)\bigr) \ge 0.
  \end{equation}
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:adelic}}\label{subsec:proof-adelic}

\begin{proof}[Proof of Theorem~\ref{thm:adelic}]
Consider the coordinate projection $\pi_0 : K_v^{m+1} \to K_v^{m+1}$ sending $e_0 \mapsto 0$ and $e_i \mapsto e_i$ ($1 \le i \le m$). At $v = \infty$, $\pi_0$ is an orthogonal projection in the standard Euclidean basis, so $\|\pi_0\|_\infty = 1$. At every finite place $v$, for any $x = (x_0, \dots, x_m) \in K_v^{m+1}$,
\[
  \|\pi_0(x)\|_v = \max_{1 \le i \le m} |x_i|_v \le \max_{0 \le j \le m} |x_j|_v = \|x\|_v,
\]
with equality on $e_1$, so $\|\pi_0\|_v = 1$. Applying $\pi_0$ sequentially at sites $x_1, x_2, x_3$ maps $T_A$ to $D_m$ via three single-site contractions of operator norm $1$. By (A2) and \eqref{eq:Pv-Dm},
\begin{equation}\label{eq:Pv-TA-lower}
  P_{v,\tau}^{\mathrm{bit}}(T_A) \ge P_{v,\tau}^{\mathrm{bit}}(D_m) = \begin{cases}
    \frac{3}{2}\log_2 m & (v \text{ finite}), \\[4pt]
    \bigl(\frac{3}{2} + \frac{\tau}{2}\bigr)\log_2 m & (v = \infty).
  \end{cases}
\end{equation}

On the other hand, applying (A3) and Theorem~\ref{thm:spectral-gap} to $T_B$ yields
\[
  P_{v,\tau}^{\mathrm{bit}}(T_B) \le H^{\mathrm{bit}}(T_B) + \tau \log_2 F_v(T_B)
  \le U_m + \tau \log_2 F_v(T_B).
\]
Inspecting the entries of $T_B = m\ket{000} + \sum_{i=1}^m (\ket{ii0} + \ket{i0i} + \ket{0ii})$, there is one entry equal to $m$ and $3m$ entries equal to $1$. Hence:
\begin{itemize}
  \item For every finite place $v$, since $m \in \Z$ gives $|m|_v \le 1 = |1|_v$, we have $F_v(T_B) = 1$ and $\log_2 F_v(T_B) = 0$.
  \item For $v = \infty$, $F_\infty(T_B) = \sqrt{m^2 + 3m} = \sqrt{m(m+3)}$, so
  \[
    \tau \log_2 F_\infty(T_B) = \frac{\tau}{2}\log_2 m + \frac{\tau}{2}\log_2(m+3).
  \]
\end{itemize}
Subtracting the upper bound for $P_{v,\tau}^{\mathrm{bit}}(T_B)$ from the lower bound \eqref{eq:Pv-TA-lower} for $P_{v,\tau}^{\mathrm{bit}}(T_A)$ yields \eqref{eq:adelic-fin} at all finite places $v$, while at $v = \infty$ the terms $\frac{\tau}{2}\log_2 m$ cancel identically to give \eqref{eq:adelic-inf}.

For any nonzero scalar $t \in K^\times$, additivity on products and the scalar rule in (A2) give $P_{v,\tau}^{\mathrm{bit}}(tT) = P_{v,\tau}^{\mathrm{bit}}(T) + \tau \log_2 |t|_v$, so the difference $P_{v,\tau}^{\mathrm{bit}}(tT_A) - P_{v,\tau}^{\mathrm{bit}}(tT_B)$ is independent of $t$. Finally, for $m = 64$ and $\tau = 1/8$, we compute $g_{64} = 0.61507459\dots > 0.615074$ and
\[
  g_{64} - \frac{1}{16}\log_2 67 = 0.23594401\dots > 0.235944. \qedhere
\]
\end{proof}

\begin{remark}[Two distinct roles of primes]
The places $v$ of $\Q(i)$ in Theorem~\ref{thm:adelic} measure the $v$-adic magnitudes of the \emph{coefficients} of the counting tensors $T_A, T_B$; they are conceptually distinct from the rational probing primes $p_{ji}$ used to define the discrete labels $(L_1(n), L_2(n), L_3(n))$.
\end{remark}

\section{Inclusion--exclusion, counting lower bounds, and congruence obstructions}\label{sec:counting-congruence}

In this section we return to the relationship between three-point tensors and prime counting in natural intervals, analyze the necessity of fixing the empty-hit coordinate $e_0$, and prove Theorems~\ref{thm:counting} and~\ref{thm:congruence}.

\subsection{Inclusion--exclusion on natural intervals}\label{subsec:natural-interval}

Let $X > 2$ and consider the \emph{unselected} dyadic interval $E_X = (X, 2X] \cap \Z$. Partition all rational primes $p \le 2X$ into three disjoint blocks $\cP_1, \cP_2, \cP_3$, and let $B_j(n) \in \{0, 1\}$ be the indicator that some prime $p \in \cP_j$ divides $F(n) = n^2 + 1$.

For any $n \in E_X$: if $n^2 + 1$ is composite, its smallest prime factor satisfies $p \le \lfloor \sqrt{n^2 + 1} \rfloor = n \le 2X$, so $\prod_{j=1}^3 (1 - B_j(n)) = 0$; conversely, if $n^2 + 1$ is prime, then since $n > X > 2$ we have $n^2 + 1 > X^2 + 1 > 2X$, so no prime $p \le 2X$ divides $n^2 + 1$ and $\prod_{j=1}^3 (1 - B_j(n)) = 1$. Expanding the product yields the exact inclusion--exclusion identity
\begin{equation}\label{eq:inc-exc}
  \#\{X < n \le 2X : n^2 + 1 \text{ is prime}\}
  = \sum_{X < n \le 2X} \prod_{j=1}^3 (1 - B_j(n))
  = C_{E_X} - S_{\{1,2,3\}}(E_X),
\end{equation}
where $C_E = S_\varnothing(E) - \sum_{j=1}^3 S_{\{j\}}(E) + \sum_{1 \le j < k \le 3} S_{\{j,k\}}(E)$ as in \eqref{eq:CE-def}. On the finite sets $A, B$ of Theorem~\ref{thm:finite}, the exact same identity holds because label $(0,0,0)$ corresponds to a prime $q > D$ while every non-zero label corresponds to a composite value: $C_A = C_B = 256 - 384 + 192 = 64$, whereas $S_{\{1,2,3\}}(A) = 64$ and $S_{\{1,2,3\}}(B) = 0$, accounting completely for the prime-count gap $0$ versus $64$.

\subsection{Symmetry obstruction to recovering \texorpdfstring{$Z_E$}{Z\_E} from \texorpdfstring{$H(T_E)$}{H(T\_E)} alone}\label{subsec:reverse-check}

\begin{proposition}[Coordinate-permutation obstruction]\label{prop:reverse-check}
Let $\tau_{01} : \C^{m+1} \to \C^{m+1}$ swap $e_0$ and $e_1$ while fixing $e_2, \dots, e_m$, and set $\widetilde{T}_A := (\tau_{01} \otimes I \otimes I)(T_A)$. Then $\widetilde{T}_A$ has the exact same flattening ranks, the exact same geometric value $H(\widetilde{T}_A) = H(T_A)$, and the exact same local values $P_{v,\tau}(\widetilde{T}_A) = P_{v,\tau}(T_A)$ at every place $v$ of $\Q(i)$, yet the coefficient of $\ket{000}$ changes from $0$ in $T_A$ to $1$ in $\widetilde{T}_A$.
\end{proposition}

\begin{proof}
Because $\tau_{01}$ is a permutation matrix, it is invertible over every field and has operator norm $1$ (with inverse of operator norm $1$) at every archimedean and non-archimedean place $v$. Hence $\tau_{01} \otimes I \otimes I$ preserves all flattening ranks, $H$, and all $P_{v,\tau}$. Meanwhile, $\tau_{01} \otimes I \otimes I$ maps the term $\ket{100}$ of $T_A$ to $\ket{000}$ and maps no other term of $T_A$ to $\ket{000}$, changing the $\ket{000}$-coefficient from $0$ to $1$.
\end{proof}

Proposition~\ref{prop:reverse-check} demonstrates that knowing $H(T_E)$ (or even all $P_{v,\tau}(T_E)$) without preserving the distinguished empty-hit basis vector $e_0$ cannot recover the prime-candidate count $Z_E$. To pass from tensor bounds to lower bounds on $Z_E$, one must keep the marked coordinate $e_0$ (to form $T_E^+$) and control the first- and second-order block statistics $C_E$ independently.

\subsection{Proof of Theorem~\ref{thm:counting}}\label{subsec:proof-counting}

\begin{proof}[Proof of Theorem~\ref{thm:counting}]
By inclusion--exclusion on the indicators $B_j(n) = \mathbf{1}\{L_j(n) > 0\}$, we have
\begin{equation}\label{eq:ZE-CE}
  Z_E = C_E - S_{\{1,2,3\}}(E),
\end{equation}
where $S_{\{1,2,3\}}(E)$ is the sum of all entries of the positive-label projection $T_E^+ = (\pi_0 \otimes \pi_0 \otimes \pi_0)(T_E)$.

\emph{Proof of \textup{(1)}.} Assume the three pairwise marginal tables of $E$ coincide with those of \eqref{eq:model-tensors}. Then $S_\varnothing(E) = 4m$, $S_{\{j\}}(E) = 2m$ for each $j$, and $S_{\{j,k\}}(E) = m$ for each $j < k$, so $C_E = 4m - 6m + 3m = m$. Moreover, for any triple $(a,b,c) \in \{1, \dots, m\}^3$ in $\supp(T_E^+)$, the $(1,2)$-marginal forces $a = b$ and the $(2,3)$-marginal forces $b = c$, while the multiplicity of $(a,a)$ in the $(1,2)$-marginal is $1$, so the coefficient of $\ket{aaa}$ in $T_E^+$ is $1$. Thus $T_E^+ = \sum_{i \in I} \ket{iii}$ for a subset $I \subseteq \{1, \dots, m\}$ of cardinality $k := |I| = S_{\{1,2,3\}}(E)$. If $k = 0$, $T_E^+ = 0$ and $2^{2H(T_E^+)/3} = 0 = k$; if $k \ge 1$, $T_E^+$ is locally isomorphic to $D_k$, so $H(T_E^+) = \frac{3}{2}\log_2 k$ and $2^{2H(T_E^+)/3} = k$. By restriction monotonicity (H1), $H(T_E^+) \le H(T_E)$, whence \eqref{eq:ZE-CE} yields \eqref{eq:exact-ZE}. For $m = 64$ and $H(T_E) \le U_{64}$, \eqref{eq:exact-ZE} gives
\[
  Z_E \ge 64 - 65^{2/3} - 32 = 15.83376\dots,
\]
and since $Z_E \in \Z$, $Z_E \ge 16$. (If additionally at most $R$ composite values carry label $(0,0,0)$, then $E$ contains at least $16 - R$ prime values.)

\emph{Proof of \textup{(2)}.} Suppose $T_E^+ \ne 0$, and write $V := \supp(T_E^+) \subseteq \mathcal{A}_1 \times \mathcal{A}_2 \times \mathcal{A}_3$ and $T_E^+ = \sum_{v \in V} c_v e_{v_1} \otimes e_{v_2} \otimes e_{v_3}$ with integers $1 \le c_v \le w$. Construct the simple graph $G = (V, \mathcal{E})$ in which two distinct vertices $u = (u_1, u_2, u_3)$ and $v = (v_1, v_2, v_3)$ are adjacent if and only if they share at least one coordinate label ($u_j = v_j$ for some $j \in \{1, 2, 3\}$).

Fix any vertex $u \in V$. For each $j \in \{1, 2, 3\}$, at most $\delta - 1$ other vertices in $V$ share coordinate $u_j$, so $\deg_G(u) \le d_0 := 3(\delta - 1) = 3\delta - 3$. Consequently, the closed $2$-neighborhood $B_G(u, 2) := \{v \in V : \dist_G(u, v) \le 2\}$ has cardinality at most
\[
  |B_G(u, 2)| \le 1 + d_0 + d_0(d_0 - 1) = 1 + d_0^2 = 1 + (3\delta - 3)^2 \le (3\delta - 2)^2,
\]
since each neighbor $v \in N_G(u)$ has at most $d_0 - 1$ neighbors other than $u$ (and $(3\delta - 2)^2 - (1 + (3\delta - 3)^2) = 6(\delta - 1) \ge 0$ for $\delta \ge 1$).

Greedily construct a maximal subset $U = \{u^{(1)}, \dots, u^{(k)}\} \subseteq V$ of vertices at pairwise graph distance at least $3$: at each step, select an undeleted vertex $u$ and delete all remaining vertices in $B_G(u, 2)$. Since at most $1 + (3\delta - 3)^2$ vertices are deleted per step,
\[
  |V| \le \bigl(1 + (3\delta - 3)^2\bigr)\, k.
\]
Write $u^{(r)} = (a_r, b_r, c_r)$ for $1 \le r \le k$, and set $A_U = \{a_1, \dots, a_k\}$, $B_U = \{b_1, \dots, b_k\}$, $C_U = \{c_1, \dots, c_k\}$. Because no two distinct vertices in $U$ are adjacent, the labels $a_1, \dots, a_k$ are pairwise distinct, and likewise for $b_r$ and $c_r$. Let $\Pi_{A_U}, \Pi_{B_U}, \Pi_{C_U}$ denote the coordinate projections onto the spans of $\{e_a : a \in A_U\}$, $\{e_b : b \in B_U\}$, $\{e_c : c \in C_U\}$, respectively.

We claim that the only vertices of $V$ surviving $\Pi_{A_U} \otimes \Pi_{B_U} \otimes \Pi_{C_U}$ are the elements of $U$. Indeed, suppose $v = (a_{r_1}, b_{r_2}, c_{r_3}) \in V$ for some $r_1, r_2, r_3 \in \{1, \dots, k\}$. Then $v$ shares its first coordinate with $u^{(r_1)}$ and its second coordinate with $u^{(r_2)}$, so $\dist_G(u^{(r_1)}, v) \le 1$ and $\dist_G(v, u^{(r_2)}) \le 1$, giving $\dist_G(u^{(r_1)}, u^{(r_2)}) \le 2$. Since distinct elements of $U$ have pairwise distance at least $3$, we must have $r_1 = r_2$, and symmetrically $r_2 = r_3$. Thus $v = u^{(r_1)} \in U$, proving the claim.

Hence
\[
  (\Pi_{A_U} \otimes \Pi_{B_U} \otimes \Pi_{C_U})(T_E^+)
  = \sum_{r=1}^k c_{u^{(r)}}\, e_{a_r} \otimes e_{b_r} \otimes e_{c_r}.
\]
Because every coefficient $c_{u^{(r)}} \ge 1$ is nonzero, rescaling $e_{a_r} \mapsto c_{u^{(r)}}^{-1} e_r$ on mode $1$ and relabeling $b_r, c_r \mapsto r$ defines a tensor restriction mapping $T_E$ (via $T_E^+$) to $D_k$. By (H1) and (H2),
\[
  \frac{3}{2}\log_2 k = H(D_k) \le H(T_E^+) \le H(T_E)
  \implies k \le 2^{2H(T_E)/3}.
\]
Therefore $S_{\{1,2,3\}}(E) = \sum_{v \in V} c_v \le w |V| \le w\bigl(1 + (3\delta - 3)^2\bigr)\, 2^{2H(T_E)/3}$, and substituting into \eqref{eq:ZE-CE} establishes \eqref{eq:general-ZE}.
\end{proof}

\begin{remark}[Natural intervals]
To apply Theorem~\ref{thm:counting}(2) to the natural interval $E_X = (X, 2X]$ of Section~\ref{subsec:natural-interval}---for instance, defining $L_j(n)$ to be the smallest prime in $\cP_j$ dividing $n^2 + 1$ (or $0$ if none exists), so that $Z_{E_X}$ equals the prime count---one would still need independent analytic control of $C_{E_X}$, $w$, $\delta$, and an upper bound on $H(T_{E_X})$. When positive-label collisions are frequent, the right-hand side of \eqref{eq:general-ZE} can be negative.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:congruence}}\label{subsec:proof-congruence}

\begin{proof}[Proof of Theorem~\ref{thm:congruence}]
If $M = 1$, every integer satisfies $n \equiv a \pmod 1$ and $\{p \le D : p \mid M\} = \varnothing$, so the result follows immediately from Theorem~\ref{thm:local-prescription} with $J = \varnothing$.

Assume now that $M > 1$. Since $M$ is odd and $a^2 \equiv -1 \pmod M$, every prime divisor $p \mid M$ is odd and satisfies $\leg{-1}{p} = 1$, hence $p \equiv 1 \pmod 4$. Set $D' := \max(D, M)$ and $J := \{p : p \text{ prime},\; p \mid M\}$. Then every $p \in J$ satisfies $p \le M \le D'$, and intersecting $\{p \le D' : p \mid n^2 + 1\} = J$ with $\{p \le D\}$ yields $\{p \le D : p \mid n^2 + 1\} = \{p \le D : p \text{ prime},\; p \mid M\}$.

Choose $J'$ from $J$ according to the prescribed sign $\varepsilon \in \{+1, -1\}$ as in Theorem~\ref{thm:local-prescription} (adding a prime $p_* > D'$ with $p_* \equiv 1 \pmod 4$ if $(-1)^{1+|J|} \ne \varepsilon$). In Section~\ref{subsec:gaussian-prime}, for each $p \in J$, we choose the Gaussian prime $\pi_p$ above $p$ with $\pi_p \equiv 1 \pmod{2\Z[i]}$ so that its nonvanishing root of $-1$ satisfies $t_p \equiv a \pmod p$; if initially $t_p \equiv -a \pmod p$, replacing $\pi_p$ by $\overline{\pi_p}$ swaps $t_p \leftrightarrow -t_p$ while preserving $\overline{\pi_p} \equiv 1 \pmod{2\Z[i]}$.

Let $\rho$ be chosen by Lemma~\ref{lem:rho} (at cutoff $D'$), set $\Delta = r \prod_{p \in J'} p$, and let $\alpha = x_1 + y_1\sqrt{\Delta}$ be the fundamental negative Pell solution of Lemma~\ref{lem:neg-pell}. Applying Lemma~\ref{lem:orientation}(1) to $(x_1, y_1)$ gives a single sign $\sigma \in \{+1, -1\}$, independent of $p$, such that
\[
  \sigma x_1 \equiv t_p \equiv a \pmod p, \qquad \text{i.e., } x_1 \equiv \sigma a \pmod p \qquad \text{for all } p \mid M.
\]
For any odd positive integer $k$, write $\alpha^k = x_k + y_k\sqrt{\Delta}$. Expanding $(x_1 + y_1\sqrt{\Delta})^k$, every term in $x_k$ other than $x_1^k$ contains a positive power of $\Delta$ and therefore vanishes modulo $p$ for every $p \mid M$. Using $x_1^2 \equiv -1 \pmod p$, we obtain
\[
  x_k \equiv x_1^k = (x_1^2)^{(k-1)/2} x_1 \equiv (-1)^{(k-1)/2} x_1 \equiv (-1)^{(k-1)/2} \sigma a \pmod p
  \qquad (p \mid M).
\]
Set $K := \prod_{p \in J} p^{\lfloor \log_p D' \rfloor}$, which is odd. Impose the simultaneous congruences
\[
  k \equiv 0 \pmod K, \qquad
  k \equiv \begin{cases} 1 \pmod 4 & \text{if } \sigma = +1, \\ 3 \pmod 4 & \text{if } \sigma = -1. \end{cases}
\]
Because $\gcd(K, 4) = 1$, there are infinitely many positive integers $k$ (an arithmetic progression of step $4K$) satisfying both congruences. Every such $k$ is odd, gives $(-1)^{(k-1)/2}\sigma = +1$, and hence satisfies
\[
  x_k \equiv a \pmod p \qquad \text{for every } p \mid M.
\]
Furthermore, for every prime power $p^e \parallel M$, we have $p^e \le M \le D'$, so $e \le \lfloor \log_p D' \rfloor$ and therefore $M \mid K$. By Lemma~\ref{lem:padic-div}(1), $K \mid y_k$, so $M \mid y_k \mid \Delta y_k^2 = x_k^2 + 1$. Thus $x_k^2 \equiv -1 \equiv a^2 \pmod{p^e}$, i.e., $p^e \mid (x_k - a)(x_k + a)$. Since $x_k + a \equiv 2a \pmod p$, $p$ is odd, and $a^2 \equiv -1 \not\equiv 0 \pmod p$, we have $p \nmid (x_k + a)$, forcing $p^e \mid (x_k - a)$. By the Chinese remainder theorem, $x_k \equiv a \pmod M$.

Finally, by Theorem~\ref{thm:local-prescription} (at cutoff $D' \ge D$), each $n = x_k$ is even, satisfies $\lambda(n^2 + 1) = \varepsilon$, has $\{p \le D : p \mid n^2 + 1\} = \{p \le D : p \mid M\}$, and for any $p \mid M$ and $p^h \le D \le D'$ satisfies $h \le \lfloor \log_p D' \rfloor$, whence $p^h \mid K \mid y_k \mid n^2 + 1$.

For the final assertion, fix any sieve level $D$ and $3m$ probing primes in $(D^{1/3}, 2D^{1/3}]$. For each hitting pattern $J$ occurring in a prescribed tensor $T$, fix a compatible square root $a_J \pmod{M_J}$ of $-1$ (where $M_J = \prod_{p \in J} p^{\lfloor \log_p D \rfloor}$). Applying the first part twice---once with $\varepsilon = +1$ and once with $\varepsilon = -1$---yields disjoint sets $E^+, E^-$ realizing the exact same hitting patterns and residue classes $n \equiv a_J \pmod{M_J}$, hence sharing the same divisibility tables $S_{E^+}(d) = S_{E^-}(d)$ ($1 \le d \le D$) and identical three-point counting tensors $T_{E^+} = T_{E^-}$, while satisfying $\lambda(n^2 + 1) = +1$ on $E^+$ and $\lambda(n^2 + 1) = -1$ on $E^-$.
\end{proof}

\section{Discussion: Arithmetic tensor geometry and the Height Machine}\label{sec:discussion}

The theorems above exhibit a striking contrast: on the pair $(T_A, T_B)$, geometric and adelic tensor functionals from arithmetic tensor geometry \cite{OAI:Euclidean, OAI:ArithmeticTensor, OAI:AdelicComparison} detect three-point structural differences invisible to scalar divisibility tables, pairwise marginals, and matrix flattening ranks. A natural conceptual question is how this emerging framework of \emph{arithmetic tensor geometry} relates to the classical \emph{Height Machine} of arithmetic and Arakelov geometry \cite{Weil51, Lang83, HS00, BG06, Zhang95, Moriwaki14}. In this section we examine this relationship structurally and illustrate it quantitatively on our sieve pair $(T_A, T_B)$.

\subsection{From Weil's Height Machine to placed tensors}\label{subsec:weil-vs-tensor}

Let $K$ be a number field with set of places $M_K$ and normalized local degrees $n_v = [K_v : \Q_{v_0}]/[K : \Q]$. Weil's Height Machine \cite{Weil51, Lang83} (see \cite[Part~B, Theorem~B.3.2]{HS00} and \cite[Chapter~2]{BG06}) associates to every projective variety $X/K$ and divisor class $D \in \Pic(X)$ a real-valued height function $h_{X, D} : X(\overline{K}) \to \R$, determined up to bounded functions $O(1)$, which is:
\begin{enumerate}
  \item \emph{additive} in the divisor class ($h_{X, D_1 + D_2} = h_{X, D_1} + h_{X, D_2} + O(1)$),
  \item \emph{functorial} under morphisms ($h_{Y, f^*D} = h_{X, D} \circ f + O(1)$), and
  \item \emph{normalized} on $(\PP^N, \cO(1))$ by the logarithmic projective Weil height
  \begin{equation}\label{eq:weil-height}
    h(x) = \sum_{v \in M_K} n_v \log F_v(x),
  \end{equation}
  where $F_v$ is the $\ell^2$ (or $\ell^\infty$) norm at archimedean places and the $\ell^\infty$ norm at finite places (changing between $\ell^2$ and $\ell^\infty$ modifies $h$ by $O(1)$).
\end{enumerate}
In Arakelov geometry \cite{BGS94, Zhang95, Gubler98, Moriwaki14}, equipping $\cL$ with an \emph{adelic metric} $\|\cdot\| = (\|\cdot\|_v)_{v \in M_K}$ removes the $O(1)$ indeterminacy, giving exact heights $h_{\overline{\cL}}(P) = \sum_{v \in M_K} n_v \lambda_{\overline{\cL}, v}(P)$ decomposed into local Weil (or Green) functions $\lambda_{D, v}(P) = -\log \|s_D(P)\|_v$ associated to an effective divisor $D = \operatorname{div}(s_D)$.

Any nonzero tensor $T \in \bigotimes_{x \in S} V_x$ over $K$ defines a projective point $[T] \in \PP\!\left(\bigotimes_{x \in S} V_x\right)(K)$, to which the classical Height Machine assigns the projective logarithmic Weil height
\[
  h(T) := \sum_{v \in M_K} n_v \log F_v(T),
\]
using the exact norms $F_v$ of Section~\ref{sec:adelic} (we write $h_{\mathrm{bit}}(T) := h(T)/\log 2$ when measuring in bits). Because $F_v(T_1 \otimes T_2) = F_v(T_1) F_v(T_2)$ holds for both Euclidean and maximum norms, $h$ is strictly additive under the Segre product $T_1 \otimes T_2$, and by the product formula $\sum_v n_v \log |c|_v = 0$, $h$ is invariant under $K^\times$ and nonnegative ($h(T) \ge 0$, by comparison with any single nonzero entry).

Yet this classical Weil height treats $T$ merely as a \emph{flat vector} in $\PP^N$. It forgets the multipartite factorization $\bigotimes_{x \in S} V_x$, does not distinguish rank-$1$ tensors from high-rank or three-party shared-index tensors of comparable coefficient size, and cannot see local rank or spectral degenerations at individual places $v$.

\subsection{Adelic tensor comparison as a multipartite First Main Theorem}\label{subsec:first-main-thm}

The key structural bridge between arithmetic tensor geometry and the Height Machine is the adelic comparison theorem \cite[Theorem~A.1(3)]{OAI:AdelicComparison} (recalled in \eqref{eq:adelic-upper}--\eqref{eq:adelic-product}). For any nonzero placed tensor $T$ over a totally imaginary number field $K$ and any weight parameter $\tau > 0$, define the \emph{local comparison gap} at place $v$ by
\[
  \delta_{v,\tau}(T) := H(T) + \tau \log F_v(T) - P_{v,\tau}(T) \ge 0
\]
(here using natural logarithms as in \cite{OAI:AdelicComparison}; dividing by $\log 2$ converts to bits). Subtracting the global product inequality $\sum_v n_v (\E[P_{v,\tau}(T)] - H(T)) \ge 0$ from $\tau h(T) = \tau \sum_v n_v \log F_v(T)$ yields the \emph{height-gap inequality}
\begin{equation}\label{eq:height-gap}
  \sum_{v \in M_K} n_v \, \E\bigl[\delta_{v,\tau}(T)\bigr] \le \tau \, h(T).
\end{equation}

Examining \eqref{eq:height-gap} as the number of tensor sites $|S|$ increases reveals a strict hierarchy refining the core identities of the Height Machine:
\begin{itemize}
  \item \emph{Zero sites (scalars $c \in K^\times$)}: $H(c) = 0$ and $P_{v,\tau}(c) = \tau \log |c|_v$, so $\delta_{v,\tau}(c) = 0$ everywhere and the product inequality collapses to the \emph{product formula} $\sum_{v \in M_K} n_v \log |c|_v = 0$.
  \item \emph{One site (vectors $x \in K^N \setminus \{0\}$)}: $W(S) = 0$, hence $H(x) = 0$. At every place $v$, applying a single-site linear functional of norm $1$ realizing $F_v(x)$ gives $P_{v,\tau}(x) \ge \tau \log F_v(x)$, while \eqref{eq:adelic-upper} gives the reverse inequality. Thus $P_{v,\tau}(x) = \tau \log F_v(x)$, $\delta_{v,\tau}(x) = 0$, and the product inequality reduces to the \emph{nonnegativity of projective Weil height} $h(x) \ge 0$.
  \item \emph{Two sites (matrices $M \in \Mat_{d_1 \times d_2}(K)$ at unit distance)}: Here $H(M) = \log \rk(M)$ is a purely geometric invariant, independent of $v$ and invariant under $\GL_{d_1} \times \GL_{d_2}$. For a square invertible matrix $M \in \GL_n(K)$, the classical Height Machine measures $v$-adic proximity to the rank-deficiency divisor $D_{\det} = \{\det = 0\} \subset \PP(\Mat_{n \times n})$ via the local Weil proximity function (in Vojta's Nevanlinna--Diophantine dictionary \cite{Vojta87, Vojta10})
  \[
    \lambda_{D_{\det}, v}(M) = -\log \frac{|\det M|_v}{F_v(M)^n} \ge 0,
  \]
  whose global sum obeys the \emph{First Main Theorem} $\sum_{v \in M_K} n_v \lambda_{D_{\det}, v}(M) = h_{\cO(D_{\det})}(M) = n\, h(M)$. As illustrated in \cite[Section~A.1]{OAI:AdelicComparison} for $M = \operatorname{diag}(1, p^m)$, at $v \mid p$ one has $F_v(M) = 1$, $H(M) = \log 2$, and $P_{v,\tau}(M) = \log(1 + p^{-m\tau})$, so the local gap $\delta_{v,\tau}(M) = \log\frac{2}{1 + p^{-m\tau}} > 0$ quantifies $v$-adic rank collapse modulo $p^m$ without requiring $M$ to be square or invertible.
  \item \emph{Three or more sites (higher-order tensors $T \in \bigotimes_{x \in S} V_x$)}: For $r \ge 3$ tensor legs, there is in general no single canonical hypersurface analogous to $\{\det = 0\}$ whose vanishing detects multipartite rank, border rank, or shared-index complexity; secant and degeneration strata have high codimension and intricate syzygies. In \cite[Sections~A.3 and~A.7]{OAI:AdelicComparison}, the local envelope
  \begin{equation}\label{eq:local-envelope}
    p_{v,\tau}(T) := \lim_{n \to \infty} \frac{1}{n}
    \inf_{T^{\otimes n} = \sum_i T_i}
    \soft_{W(S) + \tau}\bigl(H(T_i) + \tau \log F_v(T_i)\bigr)
  \end{equation}
  measures how closely high powers $T^{\otimes n}$ can be approximated $v$-adically by sums of tensors of strictly lower geometric value $H$. Whenever $T$ lies $v$-adically close to the lower-$H$ stratification $\{Z : H(Z) < H(T)\}$, $P_{v,\tau}(T)$ drops below $H(T) + \tau \log F_v(T)$ and produces a large local defect $\delta_{v,\tau}(T) > 0$. Thus \eqref{eq:height-gap} functions as a \emph{multipartite, multiplicative First Main Theorem}: it bounds the weighted sum of $v$-adic proximities to lower-$H$ degenerations across all places $v \in M_K$ by $\tau$ times the classical projective Weil height $h(T)$.
\end{itemize}

\subsection{Asymptotic regularization, Arakelov slopes, and an axiomatic dictionary}\label{subsec:dictionary}

Beyond the First Main Theorem analogy, two deeper mechanisms of the Height Machine have direct counterparts in arithmetic tensor geometry.

\paragraph{1. Asymptotic regularization: Tate limits and arithmetic volume vs.\ Strassen stabilization.}
In the Height Machine, turning an $O(1)$-ambiguous Weil height into an exact, strictly functorial invariant is accomplished by \emph{asymptotic regularization}: either Tate's limiting procedure $\hat{h}(P) = \lim_{n \to \infty} d^{-n} h(f^n(P))$ for a polarized endomorphism $f : X \to X$ with $f^*\cL \cong \cL^{\otimes d}$ \cite{CS93, Zhang95, HS00}, or the asymptotic geometry of global sections $\overline{H^0(X, \cL^{\otimes n})}$ as $n \to \infty$ in Arakelov theory (arithmetic Hilbert--Samuel, arithmetic volume $\widehat{\operatorname{vol}}(\overline{\cL})$, and asymptotic Harder--Narasimhan measures \cite{BGS94, Zhang95, Chen10, Moriwaki14}).

Arithmetic tensor geometry performs an analogous stabilization along \emph{tensor powers} $T^{\otimes n}$ ($n \to \infty$). In \eqref{eq:local-envelope}, the one-shot infimum $r_v(T) = \inf_{T = \sum_i T_i} \soft_w(H(T_i) + \tau \log F_v(T_i))$ is only subadditive on products; passing to $p_{v,\tau}(T) = \lim_{n \to \infty} n^{-1} r_v(T^{\otimes n})$ erases subexponential combinatorial overhead, and convex-analytic gradient extraction on the cone of mixed tensor powers \cite[Lemma~A.7]{OAI:AdelicComparison} (mirroring Strassen's duality for the asymptotic spectrum \cite{Strassen88, CVZ23, WZ26}) selects strictly additive local functionals $P_{v,\tau}$.

\paragraph{2. Arakelov slope theory and Gaudron--R\'emond vs.\ fixed-tensor comparison.}
In the Arakelov geometry of Hermitian and adelic vector bundles developed by Bost \cite{Bost96, Bost01}, Chen \cite{Chen10}, Gaudron--R\'emond \cite{GR13}, and Cornut \cite{Cornut18}, one studies Harder--Narasimhan filtrations, maximal and minimal slopes $\widehat{\mu}_{\max}(\overline{E})$, $\widehat{\mu}_{\min}(\overline{E})$, and successive minima of tensor products $\overline{E}_1 \otimes \cdots \otimes \overline{E}_r$. Specifically, Gaudron and R\'emond \cite{GR13} bound the \emph{infimum} of the heights of nonzero vectors in a tensor product of adelic Hermitian vector bundles in terms of the slopes and minima of the factors.

As emphasized in \cite[Introduction]{OAI:AdelicComparison}, arithmetic tensor geometry asks a complementary question: instead of minimizing height over all nonzero tensors in $\overline{E}_1 \otimes \cdots \otimes \overline{E}_r$, it \emph{fixes a specific nonzero tensor} $T$ and asks how much of its height $h(T)$ can be consumed by local spectral comparison gaps $\delta_{v,\tau}(T)$ across places. Moreover, classical slope inequalities for $\overline{E}_1 \otimes \cdots \otimes \overline{E}_r$ are governed by linear subbundles (bipartite/subspace geometry), whereas arithmetic tensor geometry endows the tensor legs with an \emph{extrinsic Euclidean (or $\operatorname{CAT}(0)$) metric placement} $S \subset \R^2$, whose mean width $W(S)$ distinguishes genuine three-party shared indices ($W(S) = 3/2$) from two-party wires ($W(I) = 1$) even when all bipartition ranks match.

Table~\ref{tab:height-dict} summarizes the structural correspondence across both frameworks.

\begin{table}[htbp]
\centering
\small
\caption{Comparison of the classical Height Machine and arithmetic tensor geometry.}
\label{tab:height-dict}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}%
  >{\raggedright\arraybackslash}p{2.7cm}%
  >{\raggedright\arraybackslash}p{6.0cm}%
  >{\raggedright\arraybackslash}p{6.1cm}@{}}
\toprule
Feature & Height Machine (Weil / Arakelov) & Arithmetic Tensor Geometry ($H, P_{v,\tau}$) \\
\midrule
Ambient objects &
Projective variety $X/K$, point $P \in X(\overline{K})$, metrized line bundle $\overline{\cL} \in \widehat{\Pic}(X)$ \cite{Weil51, Zhang95, BG06} &
Placed tensor $(T, x)$ over $K$ (or $K_v$) with legs at finite $S \subset \R^2$ \cite{OAI:Euclidean, OAI:ArithmeticTensor, OAI:AdelicComparison} \\
\addlinespace[3pt]
Multiplicative operation &
$\overline{\cL}_1 \otimes \overline{\cL}_2$ in $\widehat{\Pic}(X)$ $\implies$ exact additivity $h_{\overline{\cL}_1 \otimes \overline{\cL}_2} = h_{\overline{\cL}_1} + h_{\overline{\cL}_2}$ &
Tensor product $T_1 \otimes T_2$ in Strassen's semiring \cite{Strassen88} $\implies$ exact additivity of $H$ and $P_{v,\tau}$ \\
\addlinespace[3pt]
Additive / direct-sum rule &
Direct sum of Hermitian bundles $\overline{E}_1 \oplus \overline{E}_2$ (Harder--Narasimhan slopes \cite{Bost96, GR13}) &
Direct sum $T_1 \oplus T_2$ on $S$ $\implies$ nonlinear $\soft_w$ rule ($w = W(S)$ for $H$ and finite $v$; $w = W(S) + \tau/2$ at $\infty$) \\
\addlinespace[3pt]
Functoriality / monotonicity &
Pullback along $f : Y \to X$: $h_{Y, f^*\overline{\cL}} = h_{X, \overline{\cL}} \circ f$ (up to $O(1)$ for Weil heights) &
Inequality under tensor restrictions ($H$ nonincreasing; $P_{v,\tau}$ increases by at most $a_H(L) + \tau \log \|L\|_v$) \\
\addlinespace[3pt]
Role of geometry &
Intrinsic algebraic geometry of $X$ (ample cone, Chern forms, Green currents \cite{BGS94, Moriwaki14}) &
Extrinsic Euclidean/$\operatorname{CAT}(0)$ geometry of leg placement $S \subset \R^2$ (mean width $W(S)$ \cite{OAI:Euclidean}) \\
\addlinespace[3pt]
Archimedean analysis &
Plurisubharmonic / semipositive metrics, Fubini--Study norms, Monge--Amp\`ere measures \cite{Zhang95} &
$P_{\infty,\tau}$ plurisubharmonic in coefficients; $\frac{\tau}{2}\log q$ shift on $D_S(q)$ from $\ell^2$ norm $\sqrt{q}$ \cite{OAI:AdelicComparison} \\
\addlinespace[3pt]
Non-archimedean places &
Model metrics, Berkovich spaces, ultrametric $\ell^\infty$ norms \cite{Gubler98, BG06} &
Ultrametric norm $F_v = \|\cdot\|_\infty$, no $\tau/2$ shift on $D_S(q)$; modular $2^q$ stability \cite{OAI:ArithmeticTensor} \\
\addlinespace[3pt]
Local-to-global principle &
Product formula; First Main Theorem $\sum_v n_v \lambda_{D,v}(P) = h_D(P) + O(1)$ \cite{Vojta87, HS00} &
Height-gap bound $\sum_v n_v \E[\delta_{v,\tau}(T)] \le \tau h(T)$ \cite[Theorem~A.1(3)]{OAI:AdelicComparison} \\
\addlinespace[3pt]
Asymptotic limit &
Tate canonical height $d^{-n}h(f^n(P))$ \cite{CS93}; arithmetic volume via $H^0(\cL^{\otimes n})$ \cite{Chen10} &
Tensor-power stabilization $n^{-1} r_v(T^{\otimes n})$ \cite[\S A.7]{OAI:AdelicComparison} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Height-versus-spectral inversion on \texorpdfstring{$(T_A, T_B)$}{(T\_A, T\_B)} and the role of \texorpdfstring{$\tau$}{tau}}\label{subsec:inversion}

Evaluating the classical Weil height alongside $H$ and $P_{v,\tau}$ on our sieve pair $(T_A, T_B)$ from \eqref{eq:model-tensors} makes the distinction between the two theories completely explicit.

Since $T_A$ has $4m$ entries equal to $1$ and $T_B$ has one entry equal to $m$ and $3m$ entries equal to $1$, both tensors are primitive integral arrays over $\Q(i)$: $F_v(T_A) = F_v(T_B) = 1$ at every finite place $v$. At $v = \infty$, $F_\infty(T_A) = 2\sqrt{m}$ and $F_\infty(T_B) = \sqrt{m^2 + 3m}$. Consequently, their bit-normalized projective Weil heights (with the $L^2$/$\ell^\infty$ adelic norm of \eqref{eq:weil-height}) are
\begin{equation}\label{eq:heights-TA-TB}
  h_{\mathrm{bit}}(T_A) = \frac{1}{2}\log_2 m + 1,
  \qquad
  h_{\mathrm{bit}}(T_B) = \frac{1}{2}\log_2(m^2 + 3m) = \log_2 m + O(m^{-1}).
\end{equation}
(With the naive $\ell^\infty$ archimedean norm, the contrast is even starker: $h_\infty^{\mathrm{bit}}(T_A) = 0$ whereas $h_\infty^{\mathrm{bit}}(T_B) = \log_2 m$.)

Comparing \eqref{eq:heights-TA-TB} with Theorem~\ref{thm:spectral-gap} exhibits a \emph{complete order inversion}:
\begin{itemize}
  \item In the \emph{classical Height Machine}, $h_{\mathrm{bit}}(T_B) > h_{\mathrm{bit}}(T_A)$ for all $m \ge 4$ (with a growing gap $\frac{1}{2}\log_2 m - 1$), because $B$ concentrates $m$ empty-hit observations into the single cell $m\ket{000}$, inflating the coefficient norm.
  \item In \emph{arithmetic tensor geometry}, $H(T_A) > H(T_B)$ for all $m \ge 28$ (with a growing gap $g_m \sim \frac{1}{2}\log_2 m - \frac{3}{2}\log_2 3$), because $A$ spreads $m$ indices across the three-way shared diagonal $\sum_{i=1}^m \ket{iii}$ (weight $3/2$ per bit), whereas concentrating $m$ copies into the rank-$1$ cell $m\ket{000}$ contributes $0$ to $H$ and the remaining terms of $T_B$ lie on two-party wires (weight $1$ per bit).
\end{itemize}

Furthermore, combining the tight upper bound $H(T_A) \le \frac{3}{2}\log_2(m+3)$ of Theorem~\ref{thm:spectral-gap} with \eqref{eq:Pv-TA-lower} pins down the local comparison gaps of $T_A$ directly:
\begin{align*}
  0 \le \delta_{v,\tau}^{\mathrm{bit}}(T_A) &\le \frac{3}{2}\log_2\!\left(1 + \frac{3}{m}\right) = O(m^{-1}) && (v \text{ finite}), \\
  0 \le \delta_{\infty,\tau}^{\mathrm{bit}}(T_A) &\le \frac{3}{2}\log_2\!\left(1 + \frac{3}{m}\right) + \tau && (v = \infty).
\end{align*}
In particular, $T_A$ is nearly tight at every place: its archimedean comparison gap is $O(\tau + m^{-1})$, far smaller than the upper budget $\tau h_{\mathrm{bit}}(T_A) = \tau(\frac{1}{2}\log_2 m + 1)$ of \eqref{eq:height-gap}.

This inversion also explains the exact behavior of the weight parameter $\tau > 0$ in Theorem~\ref{thm:adelic}:
\begin{itemize}
  \item At every \emph{finite place} $v$, both $T_A$ and $T_B$ are primitive integral tensors ($F_v = 1$), so the Weil-height term $\tau \log_2 F_v$ vanishes identically and the geometric separation $P_{v,\tau}^{\mathrm{bit}}(T_A) - P_{v,\tau}^{\mathrm{bit}}(T_B) \ge g_m$ persists for \emph{all} $\tau > 0$.
  \item At the \emph{archimedean place} $v = \infty$, $\tau$ interpolates between the geometric regime ($\tau \to 0^+$, where $H$ dominates and $P_{\infty,\tau}(T_A) > P_{\infty,\tau}(T_B)$) and the classical height regime (large $\tau$, where $\tau \log_2 F_\infty(T_B) \approx \tau \log_2 m$ overtakes the geometric gap $g_m \approx \frac{1}{2}\log_2 m$). That is precisely why \eqref{eq:adelic-inf} exhibits a positive archimedean separation when $\tau < 2 g_m / \log_2(m+3)$ (e.g.\ $\tau = 1/8$ at $m = 64$), with a crossover near $\tau \asymp 1$.
\end{itemize}

\subsection{Marked coordinates, logarithmic pairs, and open directions}\label{subsec:open-questions}

A final parallel with the Height Machine illuminates the symmetry obstruction of Proposition~\ref{prop:reverse-check} and the parity-blindness result of Theorem~\ref{thm:congruence}. In Diophantine geometry, a projective height $h_X$ on an unmarked variety $X$ is invariant under coordinate permutations (and quasi-invariant under $\PGL_{N+1}$); formulating fine Diophantine counting and approximation inequalities (such as Vojta's truncated height conjecture \cite{Vojta87, Vojta10, OAI:Vojta}) requires specifying a \emph{logarithmic pair} $(X, D)$ with a distinguished boundary divisor $D$, which breaks ambient symmetry and defines proximity functions $\lambda_{D,v}$ and truncated counting functions $N^{(1)}(D, x)$.

Analogously, in our sieve setting, an unmarked tensor $T_E$ carries $\GL$-invariant spectral functionals $H(T_E)$ and locally isometric invariants $P_{v,\tau}(T_E)$ that cannot distinguish the prime-candidate cell $\ket{000}$ from $\ket{100}$ (Proposition~\ref{prop:reverse-check}). Extracting a counting lower bound on $Z_E$ (Theorem~\ref{thm:counting}) requires equipping the tensor space with the \emph{marked empty-hit coordinate} $e_0$ (to project $T_E \mapsto T_E^+$) together with pairwise marginal control $C_E$. Even then, Theorem~\ref{thm:congruence} shows that fixed-cutoff multipoint tensors and congruence classes remain blind to the global parity $\lambda(n^2+1)$ without further input about the large cofactors above $D$.

This perspective suggests three natural directions for further work:
\begin{enumerate}
  \item \emph{Natural-interval tensor estimates}: Determining whether nontrivial upper bounds on $H(T_{E_X})$ (or on the overlap parameters $w, \delta$ in Theorem~\ref{thm:counting}(2)) can be proved for natural intervals $E_X = (X, 2X]$ using bilinear or harmonic-analytic methods from parity-sensitive sieve theory \cite{FI10}.
  \item \emph{Higher-order and dynamic placements}: Extending the construction of $(T_A, T_B)$ to $r$-point counting tensors ($r \ge 4$) placed on regular polygons or higher-dimensional polytopes in $\R^d$ \cite{OAI:Euclidean}, comparing the resulting mean-width gaps against $k$-wise marginal indistinguishability.
  \item \emph{A functorial tensor height machine}: Developing a systematic theory of heights and local proximity functions on algebraic families of placed tensors (or secant/border-rank stratifications), clarifying when the height-gap inequality \eqref{eq:height-gap} is sharp and how it interacts with Bost--Gaudron--R\'emond slope bounds on tensor products of adelic vector bundles \cite{GR13}.
\end{enumerate}



\begin{thebibliography}{99}

\bibitem{BG06}
E.~Bombieri and W.~Gubler,
\emph{Heights in Diophantine Geometry},
New Mathematical Monographs \textbf{4}, Cambridge University Press, Cambridge, 2006.

\bibitem{BCG13}
P.~Borwein, S.~K.~K. Choi, and H.~Ganguli,
Sign changes of the Liouville function on quadratics,
\emph{Canad. Math. Bull.} \textbf{56} (2013), no.~2, 251--257
(\href{https://arxiv.org/abs/1109.3107}{arXiv:1109.3107}).

\bibitem{Bost96}
J.-B.~Bost,
P\'eriodes et isog\'enies des vari\'et\'es ab\'eliennes sur les corps de nombres (d'apr\`es D.~Masser et G.~W\"ustholz),
\emph{S\'eminaire Bourbaki}, Vol.~1994/95, Exp.~795,
\emph{Ast\'erisque} \textbf{237} (1996), 115--161.

\bibitem{Bost01}
J.-B.~Bost,
Algebraic leaves of algebraic foliations over number fields,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{93} (2001), 161--221.

\bibitem{BGS94}
J.-B.~Bost, H.~Gillet, and C.~Soul\'e,
Heights of projective varieties and positive Green forms,
\emph{J. Amer. Math. Soc.} \textbf{7} (1994), no.~4, 903--1027.

\bibitem{CS93}
G.~S. Call and J.~H. Silverman,
Canonical heights on varieties with morphisms,
\emph{Compositio Math.} \textbf{89} (1993), no.~2, 163--205.

\bibitem{Chen10}
H.~Chen,
Arithmetic Fujita approximation,
\emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)} \textbf{43} (2010), no.~4, 555--578.

\bibitem{CVZ23}
M.~Christandl, P.~Vrana, and J.~Zuiddam,
Universal points in the asymptotic spectrum of tensors,
\emph{J. Amer. Math. Soc.} \textbf{36} (2023), no.~1, 31--79.

\bibitem{Cornut18}
C.~Cornut,
On Harder--Narasimhan filtrations and their compatibility with tensor products,
\emph{Confluentes Math.} \textbf{10} (2018), no.~2, 3--49.

\bibitem{FI10}
J.~Friedlander and H.~Iwaniec,
\emph{Opera de Cribro},
AMS Colloquium Publications \textbf{57}, American Mathematical Society, Providence, RI, 2010.

\bibitem{GR13}
\'E.~Gaudron and G.~R\'emond,
Minima, pentes et alg\`ebre tensorielle,
\emph{Israel J. Math.} \textbf{195} (2013), no.~2, 565--591.

\bibitem{Gubler98}
W.~Gubler,
Local heights of subvarieties over non-archimedean fields,
\emph{J. Reine Angew. Math.} \textbf{498} (1998), 61--113.

\bibitem{HS00}
M.~Hindry and J.~H. Silverman,
\emph{Diophantine Geometry: An Introduction},
Graduate Texts in Mathematics \textbf{201}, Springer-Verlag, New York, 2000.

\bibitem{Hua42}
L.-K.~Hua,
On the least solution of Pell's equation,
\emph{Bull. Amer. Math. Soc.} \textbf{48} (1942), no.~10, 731--735.

\bibitem{Lang83}
S.~Lang,
\emph{Fundamentals of Diophantine Geometry},
Springer-Verlag, New York, 1983.

\bibitem{Lenstra08}
H.~W. Lenstra, Jr.,
Solving the Pell equation,
in \emph{Algorithmic Number Theory: Lattices, Number Fields, Curves and Cryptography},
MSRI Publications \textbf{44}, Cambridge University Press, Cambridge, 2008, pp.~1--23.

\bibitem{Moriwaki14}
A.~Moriwaki,
\emph{Arakelov Geometry},
Translations of Mathematical Monographs \textbf{244}, American Mathematical Society, Providence, RI, 2014.

\bibitem{OAI:Euclidean}
{\raggedright OpenAI,
\emph{Euclidean geometry in the asymptotic spectrum of tensors},
OpenAI Math Release preprint
\texttt{OAI:Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}, 2026.\par}

\bibitem{OAI:ArithmeticTensor}
{\raggedright OpenAI,
\emph{Arithmetic tensor geometry},
OpenAI Math Release preprint
\texttt{OAI:Arithmetic-tensor-geometry-December-11-2026}, 2026
(manuscript dated December 9, 2026).\par}

\bibitem{OAI:AdelicComparison}
{\raggedright OpenAI,
\emph{Adelic comparison for tensors and Hodge filtrations},
OpenAI Math Release preprint
\texttt{OAI:Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026}, 2026
(manuscript dated December 9, 2026).\par}

\bibitem{OAI:Vojta}
{\raggedright OpenAI,
\emph{Vojta's conjecture and strong Bombieri--Lang},
OpenAI Math Release preprint
\texttt{OAI:Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026}, 2026.\par}

\bibitem{Selberg49}
A.~Selberg,
On elementary methods in prime number-theory and their limitations,
in \emph{Den 11te Skandinaviske Matematikerkongress} (Trondheim, 1949),
Johan Grundt Tanums Forlag, Oslo, 1952, pp.~13--22.

\bibitem{Sittinger18}
B.~D. Sittinger,
Quotients of primes in an algebraic number ring,
\emph{Notes on Number Theory and Discrete Mathematics} \textbf{24} (2018), no.~2, 55--62.

\bibitem{Strassen88}
V.~Strassen,
The asymptotic spectrum of tensors,
\emph{J. Reine Angew. Math.} \textbf{384} (1988), 102--152.

\bibitem{TZ17}
J.~Thorner and A.~Zaman,
An explicit bound for the least prime ideal in the Chebotarev density theorem,
\emph{Algebra \& Number Theory} \textbf{11} (2017), no.~5, 1135--1197
(\href{https://arxiv.org/abs/1604.01750}{arXiv:1604.01750}).

\bibitem{Vojta87}
P.~Vojta,
\emph{Diophantine Approximations and Value Distribution Theory},
Lecture Notes in Mathematics \textbf{1239}, Springer-Verlag, Berlin, 1987.

\bibitem{Vojta10}
P.~Vojta,
Diophantine approximation and Nevanlinna theory,
in \emph{Arithmetic Geometry} (Cetraro, 2007),
Lecture Notes in Mathematics \textbf{2009}, Springer-Verlag, Berlin, 2010, pp.~111--224.

\bibitem{Weil51}
A.~Weil,
Arithmetic on algebraic varieties,
\emph{Ann. of Math. (2)} \textbf{53} (1951), no.~3, 412--444.

\bibitem{WZ26}
A.~Wigderson and J.~Zuiddam,
Asymptotic spectra: theory, applications, and extensions,
\emph{Bull. Amer. Math. Soc.} \textbf{63} (2026), no.~2, 199--331.

\bibitem{Zhang95}
S.-W.~Zhang,
Small points and adelic metrics,
\emph{J. Algebraic Geom.} \textbf{4} (1995), no.~2, 281--300.

\end{thebibliography}
\end{document}